\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{parskip,microtype,enumitem,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={High-density columnar order for hard squares of arbitrary side length on the square lattice}}
\definecolor{ochre}{gray}{0}
\definecolor{navy}{gray}{0}
\definecolor{sea}{gray}{0.16}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\setlist{itemsep=.15em,topsep=.25em}
\allowdisplaybreaks[2]
\title{High-density columnar order for hard squares of arbitrary side length on the square lattice}
\author{}
\date{December 12, 2026}

\begin{document}
\maketitle
\begin{abstract}
We consider packings of translates of an $n\times n$ square on
$\mathbb Z^2$, weighted by an activity $z$ per square. We show that for every fixed $n\ge 2$ and all sufficiently large
$z$ there are exactly $2n$ periodic extremal Gibbs measures.
Each selects one coordinate and one residue modulo $n$ in that
coordinate and is invariant under every translation in the
other direction. Every periodic Gibbs measure is a mixture of
these measures. The proof uses a count of vacancy patterns with
two prescribed boundary words and a positive decomposition of
the transfer kernel of a block. It does not use reflection positivity.
We also compute the leading correction to the pressure of
independent strips, obtain a Poisson limit for the changes of
residue along a strip, and prove surface-order bounds for the
loss of columnar order in a square.
\end{abstract}

\section{Introduction}
Let $n\ge2$ be an integer. A tile with anchor $x\in\mathbb Z^2$
occupies $x+\{0,\ldots,n-1\}^2$. A packing is a set of anchors
whose tiles are pairwise disjoint. For $z>0$, a Gibbs measure on
packings gives each admissible choice of $k$ anchors in a finite
set weight $z^k$ conditional on all anchors outside the set.
These are the Dobrushin--Lanford--Ruelle (DLR) equations
\cite[Chapter~1]{Geo}.
We call a measure periodic if it is invariant under a subgroup
of finite index in $\mathbb Z^2$. Extremality always refers to the
convex set of all Gibbs measures. Write $\sigma_x$ for the indicator of an anchor at $x$.

\begin{theorem}\label{thm:main}
For each integer $n\ge2$ there is a finite $z_0(n)$ such that
for every $z>z_0(n)$ the hard-square gas has exactly $2n$
periodic extremal Gibbs measures
\[
       \mu_{H_r},\quad\mu_{V_r},\qquad r\in\mathbb Z/n\mathbb Z.
\]
In $\mu_{H_r}$ the translation subgroup is exactly
$\mathbb Z\times n\mathbb Z$. Uniformly in physical sites $x$,
\[
 \mu_{H_r}\big(x\text{ is covered by a tile whose lower row is }
                    r\bmod n\big)\ge 1-\varepsilon_n(z),
       \qquad \varepsilon_n(z)\longrightarrow0 .
\]
The corresponding statement for $\mu_{V_r}$ interchanges the
coordinates. Each measure has exponential decay of correlations for bounded local observables. Every periodic Gibbs measure is a convex combination
of these $2n$ measures.
\end{theorem}

Hadas and Peled proved the case $n=2$ and obtained finer
directional bounds on correlations \cite[Theorems~1.1 and~1.2]{HP}.
Theorem~\ref{thm:main} addresses the two-dimensional case of their
conjecture for cubes \cite[Section~10.2]{HP}. Their proof uses
reflection positivity. We retain their geometric notion of a
stick \cite[Section~4]{HP} and replace the chessboard estimates by
a count of packings with prescribed data on two sides of a region.

For context, in a complete tiling the abscissas of the anchors
on each row agree modulo $n$. A change of this residue between
two successive rows forces a line which no tile crosses. Every
column then has the ordinate of this line as its anchor residue.
If there is no change, all anchors have the same abscissa modulo
$n$. Thus every tiling consists of parallel strips which can slide
independently. There are only $\exp(O_n(L))$ restrictions of such
tilings to a square of side $L$.

The mere availability of two symmetry-related families of
sliding tilings would be insufficient. For example, dimers of
both orientations admit independent shifts of rows or columns,
yet at every finite activity the Gibbs measure is unique
\cite{vB}. In that model there is also positive entropy per site
at full packing, as one sees by tiling disjoint $2\times2$ squares
independently. For the square gas the question is how the
rigidity of a complete tiling persists in the presence of vacancies.
A related sliding mechanism for Y-shaped particles is discussed
in \cite[Section~IV]{MNR}.

\subsection{Outline of the proof}

Put $q=z^{-1/n}$. Along a horizontal strip of height $n$, a
vacant column has weight $q$ relative to full packing. It changes
the longitudinal residue by one. Two consequences of this
observation will be used simultaneously.
\begin{enumerate}
\item On a long interval, prescribing the difference between the
two end residues costs a factor close to $1/n$. In the Euclidean
norm on pairs of end letters this compensates for summing over
both unknown ends.
\item A change on just one of two neighboring strips can force a
straight boundary for as long as the rows on either side stay
covered. Such a boundary cannot cross a perpendicular boundary
of the same kind.
\end{enumerate}
We prove versions of these statements for the unrestricted gas
in Sections~\ref{sec:two-face-loss}--\ref{sec:local-hilbert}.
In an area $A$ the leading count has at most $A/n^2$ binary
choices of weight $q$, up to an error of lower order in the
logarithm. The direction of an isolated bar of vacancies must
be recovered without an extra binary choice for each bar.
Reserving some of the choices to meet the boundary conditions
leaves enough independent trials to force long straight cuts
in the interior. Independence here pertains to the counting
bound.

Between the cuts, the transfer matrix of a rectangle acts on
words of strip residues. Its first correction to independent
strips comes from stacks of offset tiles, as in the expansions
of Ramola and Dhar \cite{RD} and Nath, Kundu and Rajesh
\cite{NKR}. For $n=2$ even a square of side $q^{-1}$ has order
one such contributions. Sections~\ref{sec:normalized-excursions}
and~\ref{sec:stack-pressure} identify a scalar correction in
operator norm. The same scalar occurs in a positive rank-one
decomposition on larger blocks (Section~\ref{sec:background}).
For related uses of fluctuating reference ensembles and
one-dimensional transfer matrices in contour arguments, see
\cite{BKL} and \cite[Sections~3--4]{JL}, respectively.
Matching the two scalar corrections allows us to join many rectangles in the
contour estimate of Section~\ref{sec:peierls}.

The repair argument for Model III of Heilmann and Lieb
\cite[Sections~5.2.2--5.2.3]{He} motivates the comparison across
a contour. Here summing the interiors of a layer of blocks
separates its two sides exactly (Section~\ref{sec:contour-def}).
We exchange interiors of two samples to obtain a pure
state for a maximizing exterior color. Identifying the color
at infinity under translation gives the exact periods and the
classification (Sections~\ref{sec:block-assembly}
and~\ref{sec:periodic-classification}). We give the pressure and one-site asymptotics in
Corollary~\ref{cor:pressure}, the longitudinal correlation scale
in Corollary~\ref{cor:sliding} and the cost of a macroscopic
loss of order in Corollary~\ref{cor:surface}.

\section{The strip transfer matrix and a block decomposition}
\label{sec:background}

Fix the side $n\ge2$. Write $q=z^{-1/n}$, $t=q^{1/n}$ and let
$u>1$ solve
\[
             u^n=1+q u^{n-1}.
\]
On a torus with periods divisible by $n$, relative to the weight of
a full tiling, a packing with $D$ uncovered sites has weight $t^D$.
We distinguish the physical sites from the block indices used below.
A tile of anchor $(x,y)$ covers the integer points in
$[x,x+n)\times[y,y+n)$. At a cut we give each piece the
vacancy factors for its own sites. A tile meeting both pieces has no
extra weight.

Let $\mathcal L=1+\log(1/q)$ and use the scales
\[
  qh\longrightarrow c_0,\quad h\in64n\mathbb N,\qquad
  S=h\lceil B_1\mathcal L\rceil,\qquad m=S/n .
\]
Here $c_0>0$ is fixed sufficiently small. We use $J=\lceil A_0\mathcal L\rceil$
for a sufficiently large fixed $A_0$ and take $B_1$ sufficiently large depending on $n,c_0$. In estimates below $O(q^a\mathcal L^C)$
allows the constant and the finite exponent $C$ to depend on $n,c_0,A_0,B_1$.
The order for choosing the constants is given in the proof of the
contour bound.

\subsection{Strip transfer and a useful normalization}

The phase $H_r$ has groups of rows $[r+in,r+(i+1)n)$ and strips
running horizontally. A tile is aligned with this phase if the
ordinate of its anchor is $r$ modulo $n$. The transposed phase is
$V_r$. In one $H_r$ strip each vacant column has weight $q$
and each tile has weight one. Normalize by $u$ per column. The residual number of
sites occupied by a tile already started, read on a horizontal line,
is a letter in $\{0,\ldots,n-1\}$. The one-step matrix $M$ has
nonzero entries
\[
 M_{s,s-1}=u^{-1}\ (s>0),\qquad M_{0,0}=q/u,\qquad
 M_{0,n-1}=1/u .
\]
Write $\bar s=(-s)\bmod n$, $d_0=1$, $d_s=u^{s-n/2}$ for $s>0$,
$D_0=\operatorname{diag}(d_s)$,
\[
 \pi_0=(1+(n-1)u^{-n})^{-1},\qquad
 \pi_s=\pi_0 u^{-n}\ (s>0),\qquad v_s=\sqrt{\pi_s}.
\]
Put $\mathsf M=D_0 M D_0^{-1}$. Conjugating $M$ as
$P_{ij}=u^i M_{ij}u^{-j}$ gives a Markov chain. It decrements a positive state and, at zero, either
waits with probability $q/u$ or goes to $n-1$ with
probability $u^{-n}$. It has stationary distribution $\pi$,
and conjugating it by $\operatorname{diag}(v)$ gives $\mathsf M$.
In particular $\mathsf M v=\mathsf M^T v=v$ and $\|\mathsf M\|_2=1$ by Jensen's inequality in $\ell^2(\pi)$.
For $0<c<C'<\infty$ the transition probabilities at
each time $l\in[c/q,C'/q]$ are uniformly positive.
Starting at $s$, choose $r\in\{0,\ldots,n-1\}$ so that
$s-l+r$ equals the desired final state modulo $n$.
Prescribe exactly $r$ waits at any $r$ of the first
$\lfloor l/(2n)\rfloor$ visits to zero, prescribing no
other waits. All those visits occur by time $l$ and the
probability of each choice is at least
$(q/u)^r u^{-nl}$. Summing the disjoint choices proves
the lower bound. Consequently the transition kernel at
that time is a convex combination of the kernel with all
rows $\pi$ and a stochastic kernel preserving $\pi$,
with weight at least $\eta>0$ on the former.
Jensen's inequality gives
\begin{equation}\label{eq:short-contraction}
 \|\mathsf M^l|_{v^\perp}\|_2\le 1-\eta.
\end{equation}
The transpose obeys the same estimate.
For the coordinate vector $e_0$ at zero we therefore have
\[
 \max\{\|\mathsf M^l e_0\|_2,\|(\mathsf M^l)^T e_0\|_2\}
 \le [\pi_0+(1-\eta)^2(1-\pi_0)]^{1/2}\le 1-\eta'
\]
for some fixed $\eta'>0$.

By contraction both bounds extend to $l\ge c/q$. Iterating
the first with $c=1$ gives, for all integers $l\ge0$,
\begin{equation}\label{eq:strip-mix}
            \|\mathsf M^l-vv^T\|\le C_n e^{-b_n ql}.
\end{equation}
Choose $B_1$ so large that the right side for $l\ge S/8$ is
$O(q^{10n+100})$.

Use inward penetration letters at both ends of an interval of
length $l$. At a cut the two letters on the opposite sides add
to $n$ if nonzero and otherwise are both zero. The balanced
strip kernel is
\[
               P_l(s,t)=(\mathsf M^l)_{s,\bar t}.
\]
It multiplies each physical endpoint of the normalized strip by $d_s$
for its inward letter. The multipliers cancel in contractions since
$d_s d_{\bar s}=1$. If $\mathcal J$ sends $s$ to $\bar s$,
then $\mathcal J\mathsf M^T\mathcal J=\mathsf M$ by direct calculation.
Thus $P_l$ is symmetric even for $l<n$. The entry $P_l(s,0)$
has a sealed far end.
We use the same convention on open faces one physical line at a time,
with a factor $d_s^{1/n}$ per line when needed. At an aligned face,
representing a group letter by $n$ identical letters is isometric
in counting measure.

\subsection{Blocks and preliminary labels}

Assign each tile to the unique mark in $n\mathbb Z^2$ that it covers.
Use blocks indexed by $\mathbb Z^2$, with block $i$ receiving the
marks in $Si+[0,S)^2$. For $p=H_r$ its adjusted physical square
is this square translated by $(0,a_r)$, where
$1-n\le a_r\le0$, $a_r\equiv r\bmod n$. This puts whole groups of
the phase in the square without changing its marks. Transpose for $V_r$.

A simple stack on $j$ consecutive groups ($j\ge2$) consists of one
misaligned tile crossing each successive internal group boundary,
all with the same horizontal projection $[x,x+n)$. The depths into
the upper group are nondecreasing, by nonoverlap. There are
\[
                 b_j=\binom{j+n-3}{n-2}
\]
depth sequences. In the rectangle of the $j$ groups over $[x,x+n)$
these $j-1$ tiles leave $n$ holes per column if the remaining
tiles in the groups are aligned. No aligned tile can cover these holes.
This rectangle is the footprint of the stack (Figure~\ref{fig:stack}).

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.34cm,y=.34cm,font=\small]
 \foreach \k/\t in {0/1,1/2,2/3,3/4}{
   \node[anchor=east,navy] at (-.3,1.5+3*\k) {$I_{\t}$};
   \foreach \x in {0,3,9,12}{
    \filldraw[fill=navy!7,draw=navy!55] (\x+.04,3*\k+.04) rectangle ++(2.92,2.92);
   }
 }
 \fill[ochre!32] (6,0) rectangle (9,12);
 \foreach \k in {1,4,8}{
   \filldraw[fill=sea!23,draw=sea,thick] (6.04,\k+.04) rectangle ++(2.92,2.92);
 }
 \draw[step=1,thin,sea!45] (6,0) grid (9,12);
 \foreach \k in {1,4,8}{\draw[sea,thick] (6.04,\k+.04) rectangle ++(2.92,2.92);}
 \foreach \k in {0,7,11}{\foreach \i in {6,7,8}{
      \fill[ochre] (\i+.5,\k+.5) circle[radius=.055cm];}}
 \foreach \k in {3,6,9}{
     \draw[navy,dashed,thick] (0,\k)--(15,\k);}
 \node[sea] at (7.5,13.15) {footprint};
 \draw[sea,|-|] (6,12.45)--(9,12.45);
 \begin{scope}[shift={(17,9)}]
  \filldraw[draw=navy!55,fill=navy!7] (0,0) rectangle (1,1);
  \node[anchor=west,navy] at (1.4,.5){aligned square};
  \filldraw[draw=sea,fill=sea!23] (0,-2) rectangle (1,-1);
  \node[anchor=west,navy] at (1.4,-1.5){offset square};
  \filldraw[draw=ochre,fill=ochre!32] (0,-4) rectangle (1,-3);
  \fill[ochre] (.5,-3.5) circle[radius=.055cm];
  \node[anchor=west,navy] at (1.4,-3.5){vacancy};
  \draw[navy,dashed,thick] (0,-5.5)--(1,-5.5);
  \node[anchor=west,navy] at (1.4,-5.5){group boundary};
 \end{scope}
\end{tikzpicture}
\caption{A stack with $n=3$, $j=4$ and penetration depths $1,1,2$.
The change of depth leaves a gap inside the stack. Counting the gaps
inside and at both ends gives exactly nine vacant sites, hence
weight $q^3$. The same weight applies to every stack length.}
\label{fig:stack}
\end{figure}

Give the block preliminary label $g_i=H_r$ if the following hold.
\begin{enumerate}
\item All assigned misaligned tiles can be partitioned into simple
stacks with $2\le j\le J$, with pairwise disjoint sets of groups.
Their footprints are contained in the adjusted square at distance
at least $3n$ from its four sides.
\item For every residue $s$, more than $3m$ assigned tiles have
horizontal anchor residue different from $s$.
\end{enumerate}
Use the transposed definition for $V_r$, and use $*$ when no
label applies. A block with label $p$ has at most $m$ assigned tiles misaligned with $p$, since the stack group sets are disjoint.
Consequently the diversity requirement in item 2 makes the label
unique, since two parallel labels would require at most $2m$ tiles in total,
and a perpendicular label would violate item 2. The stack
decomposition is unique since every misaligned tile crosses exactly
one group boundary, and adjacent crossed boundaries cannot belong
to different stacks in this definition.

Call a block correct of color $p$ if $g_i=p\ne *$ throughout its
closed supremum neighborhood of radius one. Every tile meeting its
adjusted square has its mark in that neighborhood. The margin of
the stacks therefore ensures that the transverse sides of a correct
block are sealed and the normal sides have grouped penetrations.
Here the normal sides are the ends of the strips.
Neighboring correct blocks have consistent adjusted domains.
Non-neighboring adjusted squares are disjoint. Given the two words
on the normal sides, all restrictions on the assigned tiles of a
correct block are internal. For instance, at a vertical block cut
$x=iS$ every tile crossing that cut has its horizontal mark on the
right. Its anchor and group are known from the crossing word.
The analogous statements hold after interchanging the coordinates.

\subsection{The rank-one estimate}

Define a scalar per strip column
\begin{equation}\label{eq:rho}
 \rho_*=\sum_{j=2}^{\infty} b_j q^n u^{-nj}\pi_0^j .
\end{equation}
It is $O_n(q^n)$. Use global normalization by
$(u e^{\rho_*})^{|D'|/n}$ on any physical region $D'$.
Only a constant independent of the packing has been removed.
Let $G(a,b)$ sum all fillings of a single adjusted block with
$g_i=p$, transverse faces sealed and normal words $a,b$ grouped,
including this normalization and the endpoint multipliers.
This is the kernel used on a correct block once the neighboring
preliminary labels have been fixed to $p$.

\begin{lemma}\label{lem:rank}
There is a strictly positive vector $V$ on words with
\begin{align}
 \sum_a V(a)V(\bar a)&=1,\qquad
 \|V\|_2=1+O(q^{n-1}\mathcal L^C),\label{eq:capnorm}\\
 G(a,b)&=V(a)V(b)\big[1+O(q^{n-1}\mathcal L^C)\big]\quad\text{uniformly}.
 \label{eq:rank}
\end{align}
\end{lemma}
\begin{proof}
First drop the diversity condition (item 2). For fixed words, factor out
$\prod_i P_S(a_i,b_i)$ in the normalization using only $u$. A
specified stack starting at abscissa $x$ relative to the west side
on groups $I$ of length $j$ has remaining weight
\begin{equation}\label{eq:stackratio}
  w_{x,I}(a,b)=q^n u^{-nj}
       \prod_{i\in I}\frac{P_x(a_i,0)P_{S-x-n}(0,b_i)}
                              {P_S(a_i,b_i)} .
\end{equation}
There is one copy for each depth sequence. This identity follows by
cutting the affected strips into a left and a right renewal interval.
It includes all the holes in the footprint, including any internal
gaps between the misaligned tiles. Different stacks use disjoint
groups. Thus the remaining sum is a gas of intervals with exclusion
only for a common group.

One of the two free intervals beside each stack has length at least $(S-n)/2$ and is mixed
to relative error $O(q^{10n+100})$, by
\eqref{eq:strip-mix}. For the shorter side use $P_x(a_i,0)\le1$,
and $v_0/v_{a_i}=1+O_n(q)$. This proves $0\le w_{x,I}\le2q^n$
uniformly, even for fixed atypical words. For $x\le(S-n)/2$ replace
the product in \eqref{eq:stackratio} by
\[
                \prod_{i\in I}\frac{v_0 P_x(a_i,0)}{v_{a_i}}
\]
and on the other half use its reflected expression in $b$. Split
an exact tie equally. The total error is $O(q^{n+2})$ since
there are $O(Sm\mathcal L^C)$ choices and $j\le J$.
Let $f(a)$ be the resulting sum on the
left half, including the factors $b_j q^n u^{-nj}$ and the margin
restrictions. The right sum is $f(b)$ by symmetry.

For later use, if candidates $\alpha$ with weights $w_\alpha\ge0$
occupy nonempty sets of groups, the sum $Z$ over disjoint families
satisfies
\begin{equation}\label{eq:poisson}
 1-\tfrac12\sum_i\Big(\sum_{\alpha\ni i}w_\alpha\Big)^2
 \le Z\exp\Big(-\sum_\alpha w_\alpha\Big)\le 1 .
\end{equation}
The middle expression is the probability of no conflict among
independent Poisson counts of means $w_\alpha$. The expected
number of pairs on a group gives the bound, including repeated
candidates. Here the incident sum is $O(q^nS\mathcal L^C)$.
Its square summed over $m$ groups is $O(q^{2n-3}\mathcal L^C)$.
Since $2n-3\ge n-1$,
the logarithm of the gas sum is $f(a)+f(b)+O(q^{n-1}\mathcal L^C)$.

We justify putting diversity back before concluding the comparison.
A specified family of disjoint stacks has probability at most the
product of its weights in the gas, by deleting that family.
Touching at least $m/4$ groups requires at least $l=\lceil m/(4J)\rceil$
stacks. Its probability is at most
\[
 \frac{(C S m q^n\mathcal L^C)^l}{l!},
\]
smaller than any fixed power of $q$. Otherwise at least $3m/4$
strips are untouched and independent renewal bridges at the given
words. Failure of diversity for a fixed residue forces at least
one such strip to have at most four assigned tiles of a
different residue, by averaging. On a single strip, positions for these exceptional
tiles can be listed in $O(S^4)$ ways. All other complete tiles
inside must belong to one congruence class. Its candidate intervals
are disjoint, and apart from those intersecting the listed tiles
or the clipped endpoints, an absent tile costs $q^n$. The normalized
weight is at most
$C S^4 u^{-S}(1+q^n)^m$ up to a fixed factor for the endpoints.
Since $\log u=q/n+O(q^2)$ and $P_S$ is bounded below, increasing
$B_1$ makes the sum of these probability bounds over all strips
and residues $O(q^{n+2})$. We have therefore restored diversity
with relative error $O(q^{n+2})$. Only the sum without diversity
was reflected above, since the assignment of tiles at the two
ends is asymmetric.

Under independent letters with probabilities $\pi_s$,
$\mathbb E[v_0P_x(a_i,0)/v_{a_i}]=\pi_0$. Consequently
\[
         2\mathbb E f=\rho_* Sm+O(q^{n-1}\mathcal L^C).
\]
Here the omitted endpoint and group margins cost
$O((S+m)q^n)$ by summability of $j b_j \pi_0^j$, and the tail
$j>J$ is bounded by $O(Sm q^n e^{-c_n J})$ and absorbed on increasing $A_0$. Changing one letter of
$f$ costs $O(q^{n-1}\mathcal L^C)$. Exposing the letters one at a time
and using the method of bounded differences as in \cite{McD} gives
$\mathbb E\exp[2(f-\mathbb E f)]\le \exp(O(q^{n-1}\mathcal L^C))$.
Indeed, each martingale increment has mean zero conditionally
and lies in an interval of the indicated length. Its conditional
exponential moment at any bounded parameter is at most one plus
a constant times the squared length by Taylor's formula.
Multiplication proves the bound.

Put $V_0(a)=(\prod_i v_{a_i})\exp(f(a)-\mathbb E f)$.
Jensen's inequality and the last estimate show
$1\le\|V_0\|_2^2\le1+O(q^{n-1}\mathcal L^C)$.
Since $\pi$ is invariant under $s\mapsto\bar s$, the same bounds hold
for $\chi=\sum_a V_0(a)V_0(\bar a)$ by Jensen and Cauchy--Schwarz.
Taking $V=V_0/\sqrt{\chi}$ proves \eqref{eq:capnorm}--\eqref{eq:rank}.
\end{proof}
Choose a fixed $C_*$ larger by at least two than the logarithmic
powers needed in \eqref{eq:rank}, and put
\[
                   \xi=q^{n-1}\mathcal L^{C_*}.
\]
For all sufficiently small $q$ we have the
\emph{exact positive} separation
\begin{equation}\label{eq:split}
 G=(1-\xi)R+E,\qquad R(a,b)=V(a)V(b),\quad
                    0\le E\le2\xi R .
\end{equation}
Given the physical configuration, independently mark each correct
block separated with probability $(1-\xi)R(a,b)/G(a,b)$, residual
otherwise. Summing over these marks returns the original gas.
Conditional on the words the marking does not bias the interior
of the block. The normalization of $V$ makes a joined pair of
rank-one ends contract to exactly one. This is the only reason for
distinguishing $\chi$ from the squared norm.

\section{The contour weights}\label{sec:contour-def}
We use the separation in \eqref{eq:split} on a torus with periods
divisible by $S$. Write $D_p(i)$ for a block's adjusted square and
$d(a)=\prod_j d_{a_j}$ for a word.
For the planar construction we always work inside a finite
coarse box with a thick prescribed separated exterior on a much
larger torus. No winding support occurs under these conditions.
Call every incorrect or residual block exceptional. Supports $T$ are
the connected components of exceptional blocks in the supremum
adjacency graph. Distinct supports have mutual supremum distance
at least two. Complementary regions have nearest-neighbor connectivity.
The separated blocks on each boundary component carry a common
color. Their rank-one factors separate the fillings on their two
opposite faces. On an edge between separated blocks the contraction
equals $\sum_a V(a)V(\bar a)=1$. Divide all weights by
$(1-\xi)$ per coarse block, including exceptional blocks.

The weight $\rho(\Gamma)$ of a contour is the resulting sum on
the connected support $T$, with one specified color on each
adjoining complementary region. Its factors are as follows.
\begin{itemize}
\item Use the actual physical domain between the adjusted surrounding
separated blocks. For its $D$ vacant sites and area $A$ take
$t^D (u e^{\rho_*})^{-A/n}$. Here $A=S^2|T|$, since every
separated square still has area $S^2$. On a longitudinal face with inward
word $a$ into the contour domain, multiply by
$V(\bar a)d(a)$. This is the original separated factor
$V(\bar a)/d(\bar a)$ before the change of face normalization.
Equivalently, in the gauged tensor use the cap $V(\bar a)$.
Faces transverse to the surrounding strip process are sealed.
Endpoint choices inconsistent with tiles or residues are excluded.
\item Sum the preliminary labels and correctness conditions with
the specified external labels, requiring all sites of $T$ exceptional
and their external neighbors separated. Only $T$ and its
boundary colors are retained in $\Gamma$.
\item For a correct site in $T$ use the residual coin probability
$E_{ab}/G_{ab}$, equivalently the kernel $E$ if summing
its interior in the gauged convention. For every site in $T$
include the factor $(1-\xi)^{-1}$.
\end{itemize}

\paragraph{Geometry of the contours}
Thicken the closed unit cells of
each support by a fixed distance between zero and $1/4$ in supremum
norm. Distinct supports remain disjoint. Corners of cells in the
same support that touch diagonally then have an overlap. The boundary
curves of the thickened union are simple rectilinear polygons. Their
holes correspond to finite nearest-neighbor components of the
original complement, as tiny diagonal passages between touching
cells have been closed. Walking along each polygon visits a
supremum-connected boundary of neighboring complementary cells.
Its color is forced to agree throughout by correctness. Complementary
regions meeting diagonally must satisfy the additional equality of
labels dictated by correctness, which can be imposed inside the
single contour. The filled support $\mathcal V(\Gamma)$ is the support and
all its finite holes. Filled supports of separated contours are
disjoint or nested. If $F$ is one finite hole of $T$, admissible
nested supports lie inside
$I_F=\{i\in F:\operatorname{dist}_\infty(i,T)\ge2\}$.
In fact their entire filled supports lie there. The deleted collar
is connected to the exterior of the nested contour by going to the
parent support through its one-step neighborhood, which the nested
support avoids. That neighborhood connects the entire parent support
by nearest-neighbor paths, including across its diagonal joins, and
reaches the unbounded exterior. A diagonal step between two different
complementary regions would have both intermediate orthogonal
neighbors in the support. Hence a separated nested support cannot
straddle two holes, and a diagonal contact of two complementary
colors is always checked at a single support. At any separated
cell next to a support the only requirements are its own color,
the preliminary labels of its neighbors, and its two strip words.
If it sees several supports, the label requirements apply to each
one separately. Its kernel for the two words is a product even
when the words come from different supports. Thus there is no
hidden restriction between separated contours beyond the regional
colors. For example, with exterior color $p$ and hole colors $p_F$,
the physical region contributing to the contour is exactly
\[
 D_T=\left(\bigcup_{i\in\mathcal V(\Gamma)}D_p(i)\right)
      \setminus\left(\bigcup_F\bigcup_{i\in F}D_{p_F}(i)\right).
\]
The subtracted unions are disjoint and contained in the first
union. Indeed neighboring complementary cells use equal shifts,
while nonneighbors remain disjoint for $S>2n$. This verifies the
area identity and the assigned set of marks even at concave corners.
We have
\[
 |\mathcal V(\Gamma)|\le C|T|^2,\qquad
 |\mathcal V(\Gamma)\setminus\textstyle\bigcup_F I_F|
 +\sum_F|\partial I_F|+|\partial \mathcal V(\Gamma)|\le C|T|,
\]
where boundaries count lattice bonds. The volume bound follows
from the bounding rectangle, and the second bound by covering the
one-step collar of $T$.

\paragraph{Finite domains}
Given a finite allowed set $\Omega$ and color $p$ at infinity,
let $\Xi_p(\Omega)$ sum the consistent contour configurations with
all filled supports in $\Omega$. The weight without any contours is
one. If $\Omega^c$ is nearest-neighbor connected, this is realized by requiring every
outside block on a much larger coarse torus to be separated of
color $p$. That is a finite range condition on tiles and auxiliary
coins outside $\Omega$ and in its one-step collar, with the fixed
bounded physical overshoot of crossing tiles. The event has positive
probability, since the configuration sum with no exceptional
blocks is positive. Integrating out the auxiliary randomization
amounts to multiplying the physical weight by a function of the
tiles in just that bounded-range conditioning region. Thus for
every fixed finite interior test set of anchors whose interactions
miss that region, the original hard-square Gibbs conditionals
apply. The exact decomposition follows by
summing rank-one blocks first. Given the external contours the
remaining factors in each hole are $\Xi_{p_F}(I_F)$. In particular,
the effective weights of external contours multiply, with the
usual nonintersection and nesting restrictions.

\begin{lemma}[Cutting through a separated collar]\label{lem:cut}
Let $W$ be finite, and let $U$ be a finite set disjoint from
$W$ containing $W^{+1}\setminus W$, where $W^{+d}$ denotes
the closed supremum neighborhood of radius $d$. This includes
neighbors in holes. Require all
of $U$ to be separated of one color $p$. Fix the exterior data
beyond $W\cup U$ and all crossing tiles there. Sum the fillings
of $U$, including its randomizations, subject to the required
outcomes. Up to an exterior factor, the weights in $W$ are
exactly those with $p$ boundary labels and the above caps. In
particular exterior restrictions based on the preliminary labels,
correctness and outcomes beyond $W\cup U$ do not couple the
resulting interior words. The statement applies to any exterior
data compatible with the prescription. As usual the boundary
labels impose the preliminary requirements on neighbors in $W$.
\end{lemma}

\begin{proof}
Let $D=\bigcup_{i\in W\cup U}D_p(i)$. Every boundary edge of
$D$ belongs to $U$. Apply the DLR equations with free anchor set
\[
             \{x\in\mathbb Z^2:x+[0,n)^2\subset D\}.
\]
Fixing all other anchors fixes even the crossing tiles.
The vacant area inside the cut is its area minus the fixed area
covered by entering fragments minus $n^2$ times the number of
wholly internal tiles. Thus the factor $t^D$ for this vacant
area is proportional to the required power of $z$. The adjusted
squares keep exactly their original marks. Consequently exterior
preliminary labels cannot read a wholly internal tile, and
exterior correctness can read only the prescribed preliminary
labels in $U$. Any exterior correct block adjacent to $U$
must have its color and sees fixed fragments on that side.

At faces meeting $W$ the penetration words suffice since the
transverse faces are sealed and the other crossings occupy
whole groups. The marks of crossing tiles are determined by
the words. For given words at all faces of $U$, each block
of $U$ can now be summed separately. Its factor in the original
face convention, apart from area normalization and the common
factor $1-\xi$, is
$V(a)V(b)/(d(a)d(b))$. Hence each whole face gives a separate
factor. Faces joined within $U$ sum to one and those facing
the exterior give constants. This proves the assertion, even
when a block faces $W$ on both sides. It is essential here to
fix only the separated outcomes in $U$ and to integrate the
uniform variables producing those outcomes.
\end{proof}

In Section~\ref{sec:peierls} we bound the weight of a contour
after summing over all its local data at fixed support and
boundary colors.

\section{Reconstructing vacancies from two sides}
\label{sec:two-face-loss}

We give one encoding for regions with long open faces and for
rectangles with two incoming words fixed. For now use just the
vacancy weight $t^D$ for $D$ vacant sites, before any pressure
normalization. A region $U$ is a finite union of unit cells at
lattice sites. We use supremum distance for geometric margins.
It has physical area $A$, diameter $O(S)$ and
at most $O(\mathcal L^C)$ rectilinear sides for some fixed $C$.
Count divisions of a side between open and sealed parts as
vertices. Write $P$ for its perimeter, so
$P=O(h\mathcal L^{C'})$, and $A=O(h^2\mathcal L^{C'})$.
Constants in these estimates may be enlarged by changing $C'$.

A filling includes fragments of squares meeting the boundary.
On every vertical boundary segment the mask specifies, separately
for each row, the inward penetration in $\{0,\ldots,n-1\}$ of
the crossing tile, zero for no crossing. Measure this depth to the
far edge of the tile even if it crosses a second cut. On horizontal
sides use the analogous column data. Sealed segments have depth zero.
A filling records the tiles meeting $U$ in a genuine packing and no
tiles wholly outside. Use separate end letters on each maximal row
or column interval in $U$. A bounded amount of tile data at each
corner costs $O(\mathcal L^C)$ in the logarithm.

Following the stick geometry of \cite[Section~4]{HP}, call a straight
segment between two consecutive rows a \emph{horizontal stick} if
both rows are occupied throughout it and at every abscissa the two
tiles have different horizontal anchor residues. Rotate this
definition for vertical sticks.

Choose a coordinate mesh refining the $h$-squares, with fine side
lengths comparable to $s=q^{-1+2\epsilon}$, where
$\epsilon=1/(64n)$. The fine cells also refine rectangles of
comparable side lengths $L=q^{-1+\epsilon}$. All edges can be taken
on the $n$-mesh. This is achieved by partitioning each $h$-interval
first into an integral number of nearly equal $L$ intervals, then
each of those into nearly equal $s$ intervals, each time rounding on
the $n$-mesh. Use identical subdivisions in parallel rows and columns.

Trim a fixed margin larger than $4n$ from every side of each fine cell to test crossings.
Give each trimmed cell with a full horizontal stick the label $H_r$,
where $r$ is the ordinate of the cut modulo $n$, that is, the
residue of the first row above it. A full stick spans the trimmed
width with both adjacent rows inside. Break ties by a fixed rule.
Rotate the rule for vertical sticks. If neither occurs, use the
blank label $0$. A full horizontal stick and a full vertical stick cannot coexist. At the intersection the four
occupied sites would be in four distinct tiles, whose four corners
force common anchor residues. Labels and their areas refer to
the nominal untrimmed cells. All vacant sites in the trimmed margins
will be counted in the exceptional lists.

Only large rectangles wholly contained in $U$ are used for
ordinary bars. The rest of $U$ is called the fringe. Each point of
it is within $O(L)$ of the boundary. Its area is at most
$O(h L\mathcal L^{C'})$, by covering each side by its $O(L)$
neighborhood. Label only the fine cells in the full rectangles.
The mesh is deterministic, also at the fringe.

\begin{lemma}[Uniform vacancy count]\label{lem:two-face-record}
There is a preliminary record $\mathfrak r$ including these
labels. All but $J_{\rm exc}$ vacant sites are encoded by a
subset $I$ of ordinary bins, one per straight bar of $n$ sites.
There are $|C|/n^2$ candidate bins in each nonblank fine cell
$C$, including padding, and none in blank cells or the fringe.
The record identifies every row and column segment of every
fine cell containing exceptional vacancies, and their counts
on those segments modulo $n$. As shown below, the record and $I$
thus specify the change in each row and column letter across a
complete cell before the exact positions in the bins are known.

For any fixed $B_0\ge1$ there are nonnegative numbers
$c_{\mathfrak r}(B_0)$ with
\begin{equation}\label{eq:record}
 \sum_{\mathfrak r}c_{\mathfrak r}(B_0)\le\exp(O(q^\beta h)),
 \qquad
 \sum_{\sigma\mapsto(\mathfrak r,I)}
   t^{D(\sigma)} B_0^{J_{\rm exc}(\sigma)}
 \le c_{\mathfrak r}(B_0)\,q^{|I|}
\end{equation}
for some $\beta>0$. The second inequality is for any fixed
penetrations at the eastern end of each row interval and the
southern end of each column interval, with the other ends summed
freely. The bound is uniform in the fixed words. It also holds
after either reflection, with the corresponding choice of initial
ends. The record may be enlarged by storing at most
$O(q^{\beta'}h+F+J_0)$ additional letters from a fixed finite
alphabet at positions specified by the record. Here $\beta'>0$,
$F$ is the number of occupied hidden-site flag slots defined below
and $J_0$ the number of explicitly listed exceptional sites.
The exponent $\beta$ may be decreased.
\end{lemma}

The estimate in \eqref{eq:record} is deliberately uniform
\emph{before} adding up the ordinary bins. Thus, for any fixed record,
\[
       \sum_{I\subseteq\{1,\ldots,b\}} q^{|I|}\mathbf 1_E(I)
                     =(1+q)^b\Pr(E),
\]
where the $b$ candidate bins are independent Bernoulli variables
of parameter $q/(1+q)$ in this last probability. Actual subsets
embed by putting zeros in all unused bins. A padded bit that is
impossible in a packing simply gives no completions. In particular
prescribing two adjacent sides of a rectangle of side lengths
comparable to $h$ and summing the other two gives the bound
$\exp(qA/n^2+O(q^\beta h))$.

\paragraph{Ordinary vacancy bars and the exceptional record}
Take nearest-neighbor components of the vacant sites. Call those
of size at least $n+1$ large and record all their sites. Call
components of size less than $n$ small. Record
their sites within distance $4n$ of the exterior explicitly.
The remaining small sites will be located by a diagonal scan.

For size-$n$ components use the lexicographically least site as
anchor. The vertices of a graph are all anchored connected
$n$-site shapes in $U$. Join two vertices if their anchors lie in
identical or touching $L$-rectangles and differ by at most $20n$
in at least one coordinate. Use the full mesh also at the fringe.
The degree is $O_n(L)$. Keep just the vertices realized by actual
size-$n$ components and record every connected group of at least
two vertices at its true positions. Among the singletons record
those meeting the fringe or within the trimming margin plus $4n$
of a fine line. Record also each remaining singleton for which
a row or column of the component, or an immediately adjacent one,
meets a small or large vacancy component in the same $L$-rectangle.
Let $b_{\rm c}$ count these last, contaminated singletons and
let $J_{<},J_{>}$ count small and large sites. Then
\[
                       b_{\rm c}\le 2(J_{<}+J_{>}).
\]
Indeed two singletons charged to the same offending site via
the row condition would have anchor ordinates within $n$ of
that site and hence be adjacent in the graph. The analogous
column charge is also unique.

Every remaining component has its respective rows and columns,
and their immediate neighbors, free of other vacancies up to the
edge of its $L$-rectangle. Indeed other size-$n$ components
meeting those lines there would have been adjacent to it in the
graph. In its topmost row the holes form one interval. Any gap
would contain at least $n$ consecutive occupied sites, impossible
by the component diameter. If this interval has length less than $n$,
the horizontal phase changes across it. The fully covered row above
has one phase. To at least one side these phases differ, giving a
horizontal stick all the way to the edge. The argument with the
rightmost column gives a vertical ray unless the entire component
is a vertical bar. In particular a vertical bar emits a horizontal
ray, a horizontal bar a vertical ray, and other shapes emit both.
The grid margin ensures these rays lie inside the trimmed height
or width range of the originating cell and traverse all intervening
trimmed cells. In each row of fine cells in a large rectangle,
mark the first cell without a horizontal crossing when read from
each end, if it exists. Do the same on columns for vertical
crossings. An object emitting a ray whose own cell lacks the
corresponding crossing lies in one of these marked cells. The
labels alone determine them and their area is $O_n(As/L)$ since
we mark at most two cells per row and two per column. List the
remaining size-$n$ objects in these cells explicitly. All survivors
are straight bars, since a nonstraight survivor would require
perpendicular full crossings in its cell. A vertical
bar in an $H_r$ cell starts in row residue $r$, since its column
contains no other vacancy in the trimmed cell and a gap of exactly
$n$ preserves the grouping, which the full horizontal stick fixes.
The rotated statement holds for a horizontal bar.

These last bars are called ordinary. All other vacant sites
are exceptional and their total number is $J_{\rm exc}$. In an $H_r$ cell index each
vertical bar by the actual row $y\equiv0\pmod n$ it meets and the
horizontal bin $[nj,n(j+1))$ of its column. In a $V_r$ cell use
the transpose. The distance from the seam ensures that the entire
bin and its bar are inside the trimmed cell. The cell label and
marked row determine the transverse start of a bar. The occupancy
of all ordinary bins is binary, since two bars in one bin would
have been adjacent in the graph. There are at most $|C|/n^2$ bins
in each nonblank nominal cell $C$. Pad to this number with
unused zero bins, one candidate for each marked row and
each longitudinal $n$-interval in an $H$ cell, with the
transposed indexing in a $V$ cell.

\paragraph{The record precedes the boundary words}
Split each maximal row and column interval at all fine lines,
including in the fringe. Each resulting segment has a flag slot.
If a segment contains any unlisted small sites, record their count
modulo $n$, distinguishing a positive multiple of $n$ from no sites.
The number $F$ of occupied slots is at most $2J_{<}$. The number
of available slots is $O(\mathcal L^{C'}(h^2/s+h))$, since a
segment starts at a fine line or a boundary edge. Together with
the explicit lists this determines for each segment the presence
and number modulo $n$ of exceptional sites.

On a horizontal row, at a cut between consecutive physical columns,
define the word letter to be the horizontal anchor residue of the
tile crossing that cut, and the cut coordinate modulo $n$ if none
crosses. This letter is the same on both sides. At a cut $c$
it is $c-d$ modulo $n$ at an eastern end and $c+d$ modulo $n$
at a western end with inward depth $d$. Hence at a specified cut
the phase and the penetration determine each other. Across a row
interval the difference of the two phases, right
minus left, is the number of vacancies modulo $n$. A fully covered
step leaves the phase unchanged and a vacancy advances it by one.
Define column words in the same way. Increments through a complete
cell are known before the longitudinal positions of the bars are
decoded. A horizontal bar contributes zero to a row increment, a
vertical bar contributes one in precisely its known $n$ rows, and
all exceptional increments are recorded. The same argument applies
on columns.

For later use, if $X$ is the number of selected bins in a
fixed list of length $k$, then for every residue $a_0$,
\[
 \Pr(X\equiv a_0\bmod n)
  \le n^{-1}(1+(n-1)e^{-c_nqk}).
\]
Indeed, for each nontrivial $n$th root of unity $\omega$,
\[
 \left|\frac{1+q\omega}{1+q}\right|^2
 =1-\frac{2q(1-\Re\omega)}{(1+q)^2}\le e^{-2c_nq}.
\]
Apply Fourier inversion on $\mathbb Z/n\mathbb Z$. The bound
is unchanged by conditioning on bins outside the list and
by adding a fixed offset to $X$.

\paragraph{Recovering the sites after the two initial words are known}
Use physical coordinates with $y$ increasing northwards and process
the physical diagonals $x-y$ in decreasing order. At each diagonal
resolve all declared ordinary bins whose southeast corner is on it.
For this purpose the footprint is the longitudinal $n$-bin times
the actual group of $n$ transverse rows or columns supplied by the
cell label and the marked line. The nominal $n$-grid macrocell is
only an index for counting bins.
For a vertical bar its lower row is known and the horizontal position
is in a bin of $n$ consecutive sites. In this row the sites before
the hole, read from the right, must be the forced prefix of the
tile penetrating the right end of the bin, of length $0,\ldots,n-1$.
A whole additional tile would leave no room for the hole. The bin
contains no other hole on this row by the separation rule. The
penetration follows from the initial row phase and all vacancies
strictly to the right of the bin, on strictly earlier diagonals.
This determines the hole and hence the entire bar. For a horizontal
bar use the rightmost column and read from the south. No later bin
can have a site on the present diagonal.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.74cm,y=.74cm,font=\small]
\foreach \x/\y in {-1/1,1/0,-2/-1,0/-2}{
 \filldraw[fill=sea!9,draw=sea,thick]
   (\x-.47,\y-.47) rectangle ++(1.94,1.94);
 \foreach \i in {0,1}{\foreach \j in {0,1}{
    \fill[navy!40] (\x+\i,\y+\j) circle (1.7pt);}}
}
\draw[ochre,thick,densely dashed] (-1.8,-1.8)--(1.8,1.8);
\foreach \i in {-1,1}{\fill[ochre] (\i,\i) circle (2.8pt);}
\filldraw[fill=white,draw=ochre,thick] (0,0) circle (.2);
\node[ochre] at (0,0){$v$};
\node[navy,anchor=east] at (-1.04,.22){$W$};
\node[navy] at (-.20,1.34){$N$};
\draw[->,navy,very thick] (-1,0)--(-1,-.84);
\draw[->,navy,very thick] (0,1)--(-.84,1);
\draw[->,navy,very thick] (1,0)--(1,.84);
\draw[->,navy,very thick] (0,-1)--(.84,-1);
\node[anchor=west,align=left,text width=7.3cm] at (2.92,0)
 {\textcolor{navy}{\textbf{Test at a missing site}}\\[.4em]
 An occupied $v$ would have to pair west and north.
 Here $N$ pairs west but $W$ pairs south.\\[.45em]
 The two possible corrections are $v$ and the southwest point
 on the dashed diagonal. In this packing the latter is covered.};
\end{tikzpicture}
\caption{An isolated hole after retaining two residues in each
coordinate. Arrows show one partner direction on each of its four
neighbors. The opposite circulation reverses which test fails.
The three highlighted sites have equal physical $x-y$ before
compression as well.}
\label{fig:pin}
\end{figure}

\paragraph{Finding the hidden small sites}
Maintain a list of known vacancies, initially the explicit sites,
adding the bars as they are resolved. When scanning $x-y=d$,
the induction hypothesis along a genuine branch is that every
vacancy on $x-y>d$ is known and every listed vacancy is genuine.
We prove that a finite branching procedure suffices to complete the
list on the current diagonal.

For a site $v=(x,y)$ on it, not yet listed, test the hypothesis
that $v$ is occupied. Require its physical $2n$-neighborhood to lie
in $U$, as holds for every hidden site. For each $1\le r<n$ retain
only columns of residues $x,x+r$ and rows of residues $y,y+r$
modulo $n$. Closing the gaps turns each tile into a $2$ by $2$
tile. The west, north, east and south neighbors of $v$ in this
projection are respectively at displacements
\[
             (r-n,0),\quad(0,r),\quad(r,0),\quad(0,r-n).
\]
The projections are made on the original packing. All tests can
be read within the region by completing tiles at prescribed ends
of individual line intervals.

On any retained row, complete the tile crossing the prescribed
east end if there is one. Count occupied retained sites strictly
east of the trial site up to this whole-tile boundary. Even
parity means that the trial site, if occupied, pairs west.
Indeed a complete tile contributes two, and an east partner
contributes one. Use the same calculation from the south for
the north partner. For $v$ these scans need only strictly
earlier physical diagonals.

Suppose these directions at $v$ are west and north. Then the
northern neighbor must be occupied and pair west, and the
western neighbor must be occupied and pair north. If either
neighbor is a listed vacancy, the test fails and the only proposed
addition is $v$. Otherwise test both neighbors as occupied, as
required by the hypothesis.
For the northern neighbor all retained sites strictly to its
east are on earlier diagonals except for $(x+r,y+r)$ on the
current one. For the western neighbor all retained sites strictly
to its south are on earlier diagonals except for $(x+r-n,y+r-n)$.
Use the current list for these two sites, temporarily treating an
unlisted site as occupied. Thus a failed test forces a vacancy at
$v$ or a \emph{new} vacancy at the corresponding competitor on
this diagonal. Figure~\ref{fig:pin} gives an example.

Take the first failed test in a fixed order. Make one child for
each proposed new vacancy, at most two, adding only that vacancy
and restarting the tests on the same diagonal. Already listed
sites cannot be proposed. Advance
only after a full pass without failure. On a branch consistent
with a genuine completion, any failure has a child still agreeing
with that completion.

To verify the stopping rule, suppose a genuine hidden vacancy
$v$ remains unlisted. Write $E,W,N',S$ for the numbers of
consecutive further vacancies in the four directions from $v$.
They sum to at most $n-2$ by the component size, so choose
\[
               1+\max(E,N')\le r\le n-1-\max(W,S).
\]
All four projected neighbors are occupied. Indeed the displayed
distances exceed the vacancy arms and distinct vacancy runs on
a line are separated by at least $n$ occupied sites.
The four tiles form the local picture of \cite[proof of Lemma~4.11 and
Figure~4.2]{HP}. Adjacent neighbors cannot share a tile without
covering $v$, and opposite ones are too far apart. Each of the
four distinct tiles extends away from $v$ on one axis and one
projected step to a side on the other axis. Thus it occupies one
projected diagonal neighbor. By exclusion all four diagonal
neighbors are covered exactly once.

There is no bond into the genuine vacancy from the east or south,
so the provisional directions at $v$ are west and north. Both
partner tests cannot hold, since the distinct northern and western
tiles would then cover the same northwest site. The only two
same-diagonal competitors are genuinely occupied. Thus the
provisional scans at the two neighbors give their true directions
regardless of any other unlisted vacancies. A failure is detected,
proving the induction step.

The complete vacancy set and the given end phases determine each
physical tile by splitting occupied intervals into $n$-mers on
every row and column. This also recovers all boundary depths.
In particular each leaf of the search tree represents at most one
filling at fixed record, bins and initial words. The tree is finite,
since every branching step adds a new vacancy and every other step
advances the diagonal. If a leaf with $j$ added vacancies is given
weight $\lambda^j$, the sum over leaves is at most one whenever
$2\lambda\le1$, by induction on this tree. To prescribe a different
pair of initial sides, reverse the corresponding scan directions
and use the new leading corner of each physical bar footprint.
Neither the marked lines nor the bins need to change.

\paragraph{Summability of the exceptional record}
The following estimates allow any fixed factor $\exp(CJ_{\rm exc})$.
The logarithm of the number of fine labelings is $O_n(A/s^2)$.
The component lists below can be summed over unordered collections
by exponentiating their total single-object activities. All constants
may depend on $C$ and $n$.
\begin{itemize}
\item Each grouped collection of $k\ge2$ size-$n$ objects costs
$(C_nq)^k$. The number of connected $k$-sets in the candidate graph
is at most $C_n A(C_nL)^{k-1}$. Indeed, choose a root
and a depth-first tour of a spanning tree. A tour shape needs
at most $2(k-1)$ bits for forward and return steps, with at
most $C_n L$ choices for each forward step.
Thus the log cost is $O_n(Aq^2L)$. Singletons near mesh lines
or in the fringe cost $O(q\mathcal L^{C'}(h^2/s+hL))$,
and those in first-missing cells
$O_n(qAs/L)$.
\item Put $\tau=1/[4(n+1)]$. Reserve $t^\tau$ per small and large
site. Their total reserved factor is at most $t^{\tau b_{\rm c}/2}$.
Listing the contaminated singletons anywhere therefore costs
$O_n(Aq^{1+\tau/(2n)})$ in the logarithm. The large clusters of
$k\ge n+1$ sites retain activity at most $(C_nt^{1-\tau})^k$. There are
at most $A16^k$ possible shapes with location by a spanning-tree
walk. Their sum costs $O_n(Aq^{1+3/(4n)})$.
\item Reserve $t^{1/8}$ per occupied small-site flag slot.
Since $F\le2J_{<}$ this takes at most a quarter of the exponent
per small site. With at most $n$ nonempty symbols
the log count is $O(\mathcal L^{C'}(h^2/s+h)q^{1/(8n)})$. Each remaining small site
has activity at most $C_nt^{1-\tau-1/4}$. The explicitly recorded
small sites in the exterior collar cost at most
$O_n(P\,t^{1-\tau-1/4})$. For sufficiently small $q$ the other
small sites have total cost at most one by the binary decoding
bound.
\end{itemize}
Any supplementary letters allowed in Lemma~\ref{lem:two-face-record}
cost a factor $\exp(C(q^{\beta'}h+F+J_0))$. Both $F$ and $J_0$
are known before summing the bins or the search tree. Absorb the
last two factors in the flag and explicit-site activities. The
remaining weight per hidden site is at most $C_nt^{1-\tau-1/4}$
even with the fixed tilt, hence at most $1/2$ for small $q$.

The sum of all these log costs and $O(\mathcal L^{C'})$
is at most $Cq^\beta h$ for some $\beta>0$.
Indeed $qL=q^\epsilon$, $s/L=q^\epsilon$,
$q^{1/(8n)}/(qs)=q^{1/(8n)-2\epsilon}$, and
$h q$ tends to a positive constant. Before any supplementary letters, any
$0<\beta<\min\{\epsilon,1/[8n(n+1)]\}$ absorbs the logarithmic
powers. For the extra letters also take $\beta<\beta'$. These bounds yield
the constants $c_{\mathfrak r}(B_0)$ by using the indicated
activities on the preliminary lists and flags, with the fixed
tilt $B_0$ included, and the uniform bound one on the remaining
binary tree. The only remaining vacancy weights are $q$ per
selected bin. This proves Lemma~\ref{lem:two-face-record}.\qed

\section{A bound with all boundary words open}
\label{sec:stepped-ends}
We use the following test for a cell on the $h$-mesh.
Fix $0<\eta<1/1000$ and $0<\delta<1$. Assume $hq\to c_0>0$,
where $c_0$ is sufficiently small in terms of $n,\delta$.
The witness density $\gamma>0$ will be chosen last.
A test window $W$ consists of nine by nine $h$-squares, and
$W^+$ consists of the same squares and a one-square rim
(eleven by eleven). Use the same fine mesh throughout.
Call $W$ regular horizontal if
\begin{enumerate}
\item it has at most $\delta h$ vacant physical sites,
\item except on fine row bands of combined height
at most $\eta$ times the window height, each fine row band of
height $\ell$ contains at least $\gamma \ell$ pairwise disjoint
horizontal sticks crossing the whole window, with both adjacent
rows in that band. Disjointness requires distinct counted sticks
to have disjoint sets of witnessing tiles.
\end{enumerate}
Require both adjacent rows to be at least $4n$ from the horizontal
fine lines. Transpose all the conditions for vertical regularity.
A test fails if neither direction is regular.

Every subband of height $h/8$ in a regular horizontal window
has at least $\gamma h/16$ disjoint witnesses for small $q$.
Indeed at most $9\eta h+O(s)$ of its height is lost to the failed
bands or to the two endpoint bands. The same conclusion holds for
bounded displacements of the endpoints. Each witness seals its
transverse cut across the entire width, since a tile crossing it
would give the same horizontal phase on its two rows there. We
will use this for subbands at heights $[h/8,h/4]$ and $[h/2,5h/8]$
above the bottom of the central $h$-square.

Call a row or column clean in a rectangle when it contains no
vacancy there. Every regular window has a clean column and a
clean row. A clean column forces all horizontal crossings to
have a common transverse residue. Horizontal windows of neighboring
centers agree in this residue. Indeed, in the overlap of their
horizontal projections there is a column clean through their union
by the vacancy bounds. Perpendicular families at neighboring centers
are impossible, since the subband counts give two sticks intersecting
in the overlap. These observations include diagonal neighbors and
hold after transposition.

\paragraph{The boundary tensor}
For a physical region $D$ of area $A$, let $T_D$ be the tensor
of filling sums at fixed masks on its open faces, with the remaining
faces sealed. Use the vacancy weights divided by $u^{A/n}$.
Write $\|\cdot\|_{\rm HS}$ for the Euclidean norm over \emph{all}
the open indices. Grouping identical letters in $n$-tuples and
restricting the fillings can only decrease this norm.

\begin{lemma}[Open boundary words and failed tests]\label{lem:stepped-ends}
Let $D$ be a rectilinear lattice region of diameter at most
$CS$, with at most $C\mathcal L^C$ straight sides, counting
divisions between open and sealed segments. The constant $C$
is fixed. Suppose every maximal physical row and column interval
with two open ends has length at least $aS$ for some fixed $a>0$.
The latter assumption may omit intervals passing within a bounded
distance of any corner.

Uniformly in these regions, even with the fixed tilt
$B_0^{J_{\rm exc}}$ of Lemma~\ref{lem:two-face-record},
\[
                       \|T_D\|_{\rm HS}\le \exp(o(h)).
\]
Suppose $k\ge1$ windows $W_i$ of the $h$-mesh have pairwise
disjoint enlargements $W_i^+$ in $D$, each at distance at least
$aS$ from the boundary of $D$. Use a common mesh so that each enlargement
is a union of full large rectangles and hence of full fine cells.
For $c_0$ and then $\gamma$ sufficiently small, there is $\kappa>0$
such that
\begin{equation}\label{eq:several}
 \big\|T_D(W_1,\ldots,W_k\text{ all fail})\big\|_{\rm HS}
                         \le \exp(o(h)-\kappa h k).
\end{equation}
The error is uniform in the windows and in $k$. Both bounds allow
a fixed power of $1/q$ per corner, a bounded amount of extra corner
data and multipliers $e^{O_n(q)}$ per physical boundary letter.
\end{lemma}

The cases needed below include a square of side $S$ or $3S$ with
arbitrary masks. Moving each side normally by $O_n(1)$, with
$O_n(1)$ by $O_n(1)$ patches at the corners, leaves all nonempty
intervals outside the exceptional rows and columns of length at
least $S-O_n(1)$. The same holds for a bounded offset along
part of a side, since short intervals ending at a connecting
step pass near its corner. In a $3S$ square, windows centered
in the central $S$-block have enlargements at distance at least
$S/2$ from the boundary for small $q$. We will use both a single
such window and disjoint families. In general
$k=O((S/h)^2)=O(\mathcal L^2)$ by area.

\paragraph{Reduction to marked lines}
Use Lemma~\ref{lem:two-face-record} and enlarge its record as
follows.
Suppress all row intervals on rows within $C_1L$ of the height
of any boundary vertex, counting divisions between open and
sealed segments. Here $C_1$ is sufficiently large compared to
the maximum large-rectangle side divided by $L$. A row meets
at most $O(\mathcal L^{C'})$ intervals, so this removes only
$O(\mathcal L^{C'}L)=o(h)$ intervals. Apply the rotated rule
separately to columns. Also suppress the row intervals on the
bounded margins of horizontal fine lines, with margin exceeding
the trimming distance by $4n$, and the analogous column intervals. These number at most
$O(\mathcal L^{C'}(1+S/s))$. For any suppressed interval store
both end letters when necessary, at the stated total cost.
All these choices of intervals depend on the geometry alone.

On every remaining interval the fringe is confined to two end
portions of length $O(L)$. Indeed in the relevant large-rectangle
row band the boundary has no horizontal segment or vertex, so
only the end rectangles of the interval can be cut. The same
description holds in columns. There may be no full rectangle
along a short interval, but then at least one end is sealed.
Call a line of a cell spoiled if it contains an exceptional site.
Its status is already in the record. For side words we can work on the whole trimmed height of
each cell, including any geometrically suppressed rows there. This
covers every nonsuppressed row. The rotated statements apply to
columns. In these estimates let $d$ count the spoiled rows and
columns of the cell, a number known from the record.
\begin{itemize}
\item In a $V_r$ cell each unspoiled row has phase $r$ at both
ends. Its vacancies are entire horizontal bars and the full
vertical stick fixes the phase in that row. In a blank cell all
unspoiled rows are fully covered. Consecutive such rows have
the same phase since a difference would give a full horizontal
stick. In both cases store both side words on the trimmed height. This takes $O_n(1+d)$ letters since a spoiled row breaks
at most two adjacencies and its location is known.
\item For an $H_r$ cell first ask whether there is an abscissa
in the trimmed interior whose \emph{whole fine-cell column}
is unspoiled. The flags and lists decide this. If there is none, store
both entire side words at cost $O_n(d)$, since at least a
fixed fraction of the columns are spoiled. No grouping equality
is required in this case.

Otherwise choose such a column. On every complete $r$-group
in the trimmed interior that meets no spoiled row, the row word
at either end is constant on the group. Indeed, the vertical
vacancy bars preserve the column grouping, so the full horizontal
stick fixes the grouping to $r$. In each complete group the
chosen column consists either of one tile or of a complete bar.
The horizontal phase on the column's eastern cut is therefore constant over that group,
even for a vacant bar. Propagating to either cell end preserves
this equality since every ordinary bar in the group contributes
equally on all its rows. Incomplete groups at the trimmed ends
contain only suppressed rows.
\item At a vertical seam between $H_r$ and $H_{r'}$, $r\ne r'$,
the word may already have been stored in its entirety. Otherwise
it obeys both groupings except for spoiled groups and the bounded
end margins. Consecutive rows belong to a common group in at least
one grouping. Deleting $O_n(d+1)$ rows or equalities therefore
leaves at most $O_n(d+1)$ constant intervals, where $d$ is the
sum of the two spoiled-line counts. The deleted positions are known. Store the word on that seam. A sealed vertical face gives a prescribed row word.
\end{itemize}

If a row interval has a sealed end, or a stored
entire word, or contains a $V$ or blank cell or a change between
adjacent $H$ residues, it therefore
has at least one fixed cut. Its end letters follow from that
cut and the increments once the ordinary subset is specified.
The rotated argument applies to columns.

There remain only intervals with two open ends and a homogeneous
interior of $H_r$ cells, and their transposes. In each complete
$r$-group of rows in the trimmed interior of the easternmost
such cell, the letters on its eastern edge are equal except possibly for the
spoiled groups. The case with no unspoiled column was removed
already. Store all letters of spoiled groups at that edge. All vacancies
in the fringe are exceptional, so the recorded increments carry
these letters to the actual terminal. We do not need equality
at the arbitrary terminal itself.
Store the additional letters of any group split by the geometric
suppression convention, at most a bounded number of letters at
each end of a suppressed row band per incident interval.
This rule also covers the ends of fine bands.
The positions of all stored letters are specified before summing
any ordinary subset. Their logarithmic cost is $O(q^{\beta'}h+F+J_0)$
for some $\beta'>0$. Indeed each spoiled line is charged to a flag
or an explicit site on just a bounded number of incident sides.
The number of fine cells is $O(A/s^2)$, and
the suppressed lines have a power saving since $L/h=O(q^\epsilon)$.
This justifies the use of the enlarged record in
Lemma~\ref{lem:two-face-record}.

For clarity, all rows of a complete group retained in this
last case have the same interval endpoints, the same open sides,
and the same sequence of fine cells. Indeed there is no boundary
vertex or fine-band endpoint between them. Whether a whole word
was stored at an interior cut because a column test failed, or
because of a change of label, is also common to the group. The
group has exactly one row with coordinate zero modulo $n$.
Consequently one pair of physical end letters per group suffices.

Let $g$ be the number of remaining homogeneous two-open intervals
on marked rows or columns, omitting split and spoiled
end groups where the whole word has already been stored.
The preliminary record determines these lines. For each take the
two \emph{physical} end letters as coordinates of $a'$. Use $b'$ for all other
mask coordinates. For a fixed preliminary record, $a'$ and
ordinary subset, there is at most one $b'$ compatible with these
data. In fact the unmarked rows in each unspoiled complete group
get their letters from the marked row on the same inner cut.
Every other unretained interval has a prescribed letter at some
cut. Propagate from those cuts by the known increments.
Any corner data are included in the preliminary record. This
argument applies to the full masks with a letter per physical
line. If they instead specify all crossing tiles, the same
conclusion holds after storing corner data. On every straight
edge a run of identical nonzero depths is partitioned into
intervals of $n$ consecutive sites determined by its first end.
A clipped interval meeting the end of an edge is determined by
the stored corner data.

\paragraph{Paying for the open letters}
For each retained marked row, the two letters in $a'$ determine
the number of ordinary vertical bars on that row modulo $n$,
after subtracting the known exceptional increment. The count is
a sum over the bins of that row. The same observation on marked
columns uses horizontal bars. The $g$ sums use disjoint lists
of bins, each of length at least $aS/(2n)$ for small $q$,
since both end portions of the fringe are $O(L)$.
Also $g=O(S\mathcal L^{C'})$ by the perimeter bound.

At a fixed record $\mathfrak r$ write its tensor contribution as
\[
                 c_{\mathfrak r}(B_0)(1+q)^b u^{-A/n}\,U(a',b'),
\]
where $b$ counts all candidate bins. Use $B_0=1$ for the original
tensor and omit records with zero weight. If $A_{\rm bl}$ denotes
the area of the nominal blank cells then $b\le(A-A_{\rm bl})/n^2$,
so
\[
       (1+q)^b u^{-A/n}
          \le \exp\{-qA_{\rm bl}/n^2+O(q^2A)\},
          \qquad q^2A=O(\mathcal L^2)=o(h).
\]

Write $\Pr_{\mathfrak r}$ for the product law on the $b$ bins
and $\mathcal R(a')$ for the $g$ required congruences on their
disjoint lists. At fixed $a'$ and $I$ at most one $b'$ can
occur, and then all initial letters in \eqref{eq:record} are
known. The normalized mass from this $I$, summed over $b'$,
is at most $q^{|I|}/(1+q)^b$ and vanishes unless $\mathcal R(a')$
holds. Therefore
\begin{equation}\label{eq:mass-words}
  \sum_{b'}U(a',b')\le\Pr_{\mathfrak r}(\mathcal R(a'))
        \le R_g,\qquad R_g=n^{-g}\exp\{C_n e^{-c_n a qS}g\}.
\end{equation}
The last estimate follows by Fourier inversion on each list and
still holds if all but $\lfloor aS/(4n)\rfloor$ trials per list
are fixed arbitrarily. Since $qS$ grows at least proportionally
to $\mathcal L$ and $g=O(S\mathcal L^{C'})$, we have
$n^g R_g=\exp(o(h))$. There are at most $n^{2g}$ choices of $a'$,
so
\[
             \|U\|_{\rm HS}^2
        \le \sum_{a'}\Big(\sum_{b'}U(a',b')\Big)^2
        \le n^{2g} R_g^2 .
\]
Summing over the records by the triangle inequality and
\eqref{eq:record} proves the unrestricted estimate. The permitted
corner and boundary factors have total logarithm
$O(\mathcal L^{C'}+qP)=o(h)$, with $P$ the perimeter.

For the second estimate we will use the following consequence of
the same argument. At fixed $a',b'$, if every filling contributing
to a restriction $U_*$ satisfies a condition $E(a',b',I)$, then
\begin{equation}\label{eq:necessary-bins}
      U_*(a',b')\le
      \Pr_{\mathfrak r}\big(\mathcal R(a')\cap E(a',b',I)\big).
\end{equation}
The event on the right may include bin sets with no completion.
There is no conditioning on the given boundary words.

\section{Forcing crossing sticks in the interior}
\label{sec:local-hilbert}

We prove \eqref{eq:several} for all $k\ge1$ together. The useful
property of a test is that its input phases can be read from
just one direction. This allows the same end trials to be saved
for \eqref{eq:mass-words} even when several windows use the same
row or column.

\paragraph{Removing windows with many exceptions or blank cells}
Fix small positive constants $\tau$ and $\theta$, to be specified
below. The contribution from fillings with
$J_{\rm exc}\ge\theta kh/4$ is bounded in norm by
$2^{-\theta kh/4}\exp(o(h))$ by applying the unrestricted estimate
with tilt $2B_0$ in place of $B_0$. Also, if at least $k/4$ enlargements contain more than
$\tau h^2$ blank area each, the scalar factor of their common
record gives
\[
 \exp\{-qA_{\rm bl}/n^2+O(q^2A)\}
     \le \exp\{-q k\tau h^2/(4n^2)+o(h)\}.
\]
Here we used disjointness. The unrestricted norm estimate on $U$
and summation over the records give the required bound on this
part as well.

In every remaining filling at least $k/2$ windows have both
\[
     J_{\rm exc}(W_i^+)\le \theta h,\qquad
     A_{\rm bl}(W_i^+)\le \tau h^2.
\]
We can sum over choices of these windows. The first inequality
need not be determined by the record. Its consequences for the
number of spoiled rows and columns in any union of fine cells
are available from the flags and explicit lists. In particular,
we can reject a proposed window if either number exceeds $\theta h$.
We use these necessary conditions under the original product law
of the bins throughout, without conditioning on the number or
location of hidden sites.

\paragraph{A trial using phases from the east}
Fix the record, all mask indices $a',b'$ and one such window $W$.
To obtain the phase on a marked row at a fine cut, start with the
east end of its physical interval and subtract the increments
up to that end. Use recorded increments on the fringe and for
all exceptional sites. Each selected bin of an $H$ cell on this
marked row contributes one, and bins of $V$ cells contribute
zero since each horizontal bar has length $n$. This rule defines
a phase for \emph{every} bin string, including padded strings.
For a genuine completion it gives the physical phase. In particular
the phase computation only reads horizontal-strip bins indexed by
this very marked row. We use the transposed rule on marked columns.

Inside $W^+$ take rectangles $R$ and $T$ with edges on the fine
mesh and the same vertical range. Let $R$ be to the east of $T$,
with disjoint horizontal ranges. Take two consecutive marked rows
$y,y+n$ in this common range. Suppose the first has at least
$\alpha h$ horizontal-strip bins in $R$ for a fixed $\alpha>0$.
These are the bins in cells with label $H_r$ for any $r$.
Require that no exception occurs in $T$ on any row from $y$
through $y+n$. This is known from the record. Use pairs with
starting rows more than $8n$ apart.

The trial for one pair uses the following bits.
\begin{enumerate}
\item In $T$ require zeros for all bins that could put a bar
on any row from $y$ through $y+n$. For example, take every
bin whose nominal $n$ by $n$ index square meets the row range
enlarged by $n$ on both sides. The actual transverse group
may be shifted from its index square by at most $n-1$.
\item In $R$ require all horizontal-strip bins on the second
marked row to be zero. On the first require either no selected horizontal-strip
bin or exactly one. Choose between these two counts so that the
phases on the east edge of $T$ differ. Break a tie deterministically.
\end{enumerate}
To make the choice, expose all bits for the phase calculation
apart from the trials. In the second step the two counts change
the first phase by one modulo $n$ while leaving the second fixed,
so at least one count works. No trial on another pair affects
these two phases. The sets of trial bits for distinct pairs are disjoint by the spacing.

Call the trial successful when these requirements on bits hold.
In any completion, all rows between and including the two marked
rows are then fully occupied throughout $T$. The different phases
at its east edge force a difference between some adjacent pair
of these rows, hence a full horizontal stick across $T$. Sticks
from different successful pairs have disjoint witnessing tiles.
The implication only concerns strings with a completion. The
success event itself is defined on the entire product space.

At most $C_nh$ trial bits per pair remain unexposed. The conditional
probability of success is at least
\[
          \min\{1,\alpha hq\}(1+q)^{-C_nh}
                    \ge p_*(\alpha,c_0,n)>0,
\]
using the probability of exactly one selection among at least
$\alpha h$ bits when that count is chosen. The bound is uniform
in the phases entering $W^+$ and the other exposed bits. For $M$
such trials with $X$ successes, conditional iteration gives
\[
          \mathbb E e^{-X}
                \le \big(1-(1-e^{-1})p_*\big)^M .
\]
In particular the probability of fewer than a sufficiently small
fixed fraction of successes is at most $e^{-cM}$. Reflection or
transposition gives the trials using phases from each other side.

\paragraph{Necessary events for one failure}
For each failed $W$ under consideration we now find a bin event
of one of five types. One type only counts bins. Each of the
other four uses phases propagated from one specified side.
Given those entering phases, each event has probability at most
$e^{-ch}$ over the bits of $W^+$. All trial pairs below can be
chosen by a fixed rule from the record before any bits are read.

\begin{enumerate}
\item If $W$ has more than $\delta h$ vacancies, then
$W^+$ has at least $(\delta-\theta)h/n$ selected ordinary bins.
Their expected count is at most $121h^2 q/n^2$. Choose $c_0$
small enough that the mean is at most $\delta h/(4n)$ for small
$q$ and take $\theta<\delta/2$. For the bin count $Z$, use
$\Pr(Z\ge 2a)\le 2^{-2a}\mathbb E2^Z\le(e/4)^a$
with $a=\delta h/(4n)$.

\item Suppose both orientations of labels have area at least
$\tau h^2$ in $W^+$. Partition $W^+$ into a fixed sufficiently
fine grid of comparable rectangles, rounding to the fine mesh.
Choose the grid so that any grid row and grid column together
have area less than $\tau h^2/2$. Some rectangle $R_H$ has
horizontal area at least a fixed positive multiple of $h^2$.
After deleting its grid row and column some remaining $R_V$
has vertical area at least a fixed positive multiple of $h^2$.
Let $T$ have the vertical range of $R_H$ and the horizontal
range of $R_V$.

In $R_H$ at least $\alpha_1 h$ marked rows each have at least
$\alpha_1 h$ horizontal-strip bins, for some $\alpha_1>0$
depending on $n,\tau$. Indeed the total number of these bins
is the horizontal area divided by $n^2$, and a row has at most
$11h$ bins. Exclude the ends and the $O_n(\theta h)$ pairs
spoiled by exceptions in $T$. For $\theta$ sufficiently small
we may still take at least $\alpha_2 h$ spaced pairs, with
$\alpha_2>0$. Use trials from the side of $R_H$. The rotated
construction works for $R_V$. A horizontal and a vertical full
stick cannot both occur in $T$. Thus one of the two families
must have no successful trial. Each alternative costs $e^{-ch}$
using its own input direction.

\item Otherwise all but at most $2\tau h^2$ sites of $W^+$ have
one orientation of label. Suppose it is horizontal. Use $T=W$
and for $R$ take the strip of width $h$ immediately east of $W$
over its full height. The row bands having less than half their
strip area horizontally labeled have combined height at most
$4\tau h\le 9\eta h/4$ on choosing $\tau$ sufficiently small.
In each other band of height $\ell$, at least $c_n\ell$ marked
rows have at least $c_nh$ horizontal-strip bins in $R$, by the
same count as above.

Discard also the bands with more than $\nu\ell$ distinct rows
spoiled by exceptional sites in $W$, for a sufficiently small
fixed $\nu>0$. Their total height is at most
$\theta h/\nu\le9\eta h/4$ for small enough $\theta$. In each
remaining band we can choose at least $c'_n\ell$ admissible
spaced pairs. Indeed one spoiled row eliminates at most two
consecutive marked pairs, and we leave an extra $10n$ margin
at both ends of each band. This also ensures spacing between
bands and the required distance of the witnesses from fine lines.

For sufficiently small $\gamma$ the probability of fewer than
$\gamma\ell$ successes in this band is at most $e^{-c\ell}$.
If the vacancy bound holds and $W$ fails, remaining bands of
combined height at least $9\eta h/2$ must have too few successes.
For a specified set of bands, expose all other bits in $W^+$
except the trials on these bands. Their trial sets are disjoint,
and their required counts are fixed by the exposed bits and
entering phases. The lower-tail bounds therefore multiply. A
union bound over sets of bands costs $2^{O(h/s)}=\exp(o(h))$.
This gives the required $e^{-ch}$ estimate from the east.
Use the transposed construction for dominant vertical labels.
\end{enumerate}
We may choose the constants in the order
$\delta,\eta,c_0,\tau,\theta,\gamma$, with $\nu$ fixed before
$\theta$.

\paragraph{Several windows and the reserved trials}
Among the at least $k/2$ retained windows, some subcollection
of size at least $k/10$ uses one common type. The sum over the
choice of subcollection and type costs at most $C^k$. It suffices
to estimate the intersection of the necessary events on that
subcollection with $\mathcal R(a')$ in \eqref{eq:necessary-bins}.

For tests using phases from the east, reserve the westernmost
$\lfloor aS/(4n)\rfloor$ bins of every retained marked row list
in \eqref{eq:mass-words}, and the same number at the southern end
of every retained marked column list. These bins are outside every
enlargement. Indeed on each list the nominal bins fill the
homogeneous interior consecutively and the terminal fringe has
length $O(L)$, whereas each enlargement is at distance at least
$aS$ from the boundary. No phase read from the east into a
selected window uses these reserved bits. On its marked row the
reservation lies to the west or on a different physical interval,
and horizontal bars in the column lists contribute zero modulo $n$.

Expose all other nonreserved bits outside the selected enlargements.
Process these enlargements in decreasing order of their eastern
edges, breaking ties arbitrarily. If two have intersecting row
ranges their horizontal ranges are disjoint. Thus, on every row
of the next enlargement, all increments needed from strictly east
of it are already exposed or recorded. Given the history, its
own bits still have their original product law. The conditional
probability of its necessary event is at most $e^{-ch}$ by the
one-window estimate. Expose all its bits before continuing. For
the other three directions rotate the ordering and reservations.
For the bin-count events disjointness alone gives the product
bound, and either end of each list may be reserved.

Integrate the reserved trials last. They are independent of the
events just tested, and the congruences still cost at most $R_g$
uniformly in the exposed bits by \eqref{eq:mass-words}. Hence
for the remaining part $U_*$ at fixed $a',b'$ we have
\[
                     U_*(a',b')\le C^k e^{-c h k/10}R_g .
\]
At fixed $a'$ the unrestricted sum over $b'$ is at most $R_g$.
Using the product of these two bounds for the sum of squares gives
\[
         \|U_*\|_{\rm HS}\le n^g R_g C^{k/2}e^{-c h k/20}.
\]
The factor $C^{k/2}$ is absorbed by decreasing the rate for large
$h$. The remaining record and normalization costs are $\exp(o(h))$
for the entire region. Together with the first two discarded parts
this proves \eqref{eq:several} and Lemma~\ref{lem:stepped-ends}.\qed

\section{Excursions in a box with aligned ends}
\label{sec:normalized-excursions}

Fix $0<c_-<c_+<\infty$. Consider a rectangle of $X$ columns
and $nk$ rows, with $c_-\le qX\le c_+$ and $1\le k\le c_+/q$.
Seal the north and south sides. Every tile crossing the east or
west side must occupy a whole group of $n$ consecutive rows in the
grouping determined by the bottom of the rectangle. For the two
inward penetration words $e,w\in\{0,\ldots,n-1\}^k$ let $F_k(e,w)$
be the filling sum with weight $t^D u^{-Xk}$ for $D$ vacancies.
A cut between successive groups is \emph{active} if a tile crosses
it somewhere in the rectangle. Let $K_k$ be the restriction to
fillings in which every such cut is active. Here and in
Section~\ref{sec:stack-pressure}, $\|\cdot\|_2$ on matrices denotes
the operator norm on face words in counting measure.

\begin{lemma}[Cost of an active interval]\label{lem:excursion-norm}
For all sufficiently small $q$ and all $2\le k\le c_+/q$,
\[
                  \|K_k\|_2\le C e^{-\kappa k}
\]
for some $C,\kappa>0$ depending only on $n,c_-,c_+$.
\end{lemma}

\begin{proof}
To apply Lemma~\ref{lem:two-face-record} even for small $k$,
put $a=\lceil 1/(qk)\rceil$ independent copies one above another.
There are $H=ak$ groups, with $1\le qH\le 1+c_+$. Both dimensions
of the resulting rectangle are comparable to $h$. Prescribe the
same east word in each copy and either prescribe the west word
or sum it freely in each copy. These fillings embed injectively in
the large rectangle with the common seams sealed. Even the tiles
crossing the vertical sides stay within their respective bands.
Weights multiply, so an entry or row sum raised to the power $a$
is a sum on the large rectangle. We record vacancies just once
on this rectangle. An ordinary vacancy bar may straddle a seam.
All tests below use the physical marked lines of the full rectangle.

For a record $\mathfrak r$ with $b\le XH/n$ bins let
$\mathbb E_{\mathfrak r}$ denote expectation for independent
occupations with probability $q/(1+q)$. Suppose a nonnegative
function $U$ of the record and occupied bins satisfies
$U\le 2J_{\rm exc}$ on every filling being counted.
Since $1\le e^{2J_{\rm exc}}e^{-U}$ there, \eqref{eq:record}
with tilt $\exp(2)$ bounds the normalized sum by
\begin{equation}\label{eq:stacked-record}
 e^{O(q^\beta H)}\sup_{\mathfrak r}
  \left[(1+q)^b u^{-XH}\,\mathbb E_{\mathfrak r} e^{-U}\right].
\end{equation}
The east and south data are fixed as required by that estimate.
Taking $U=0$ and using $\log u=q/n+O_n(q^2)$ gives, after taking
$a$th roots and reducing $\beta$ if necessary,
\[
             \sup_e\sum_w F_k(e,w)\le e^{O(q^\beta k)}.
\]
Reflection gives the same column bound.

\paragraph{Two specified words}
For fixed $e,w$, each row of group $i$ in a copy has vacancy count
$X-e_i-w_i$ modulo $n$. Each column of the full rectangle has
vacancy count zero modulo $n$. On every marked row test the
prescribed congruence using just the vertical bars indexed by
that row, and on marked columns use the horizontal bars.
The other orientation contributes multiples of $n$. Thus a
failed test requires an exceptional vacancy on that line, and
the number $U$ of failures is at most $2J_{\rm exc}$.

These tests partition the bins into disjoint lists. For a list
of length $N$ we have $qN=O(1)$. The probability of failure is
at least $d qN$ for some fixed $d>0$. For residue zero use
exactly one success, and for every other residue use zero successes.
Hence $\mathbb E_{\mathfrak r}e^{-U}\le e^{-d'qb}$ with
$0<d'=(1-e^{-1})d<1$, decreasing $d$ if needed. The logarithm
of \eqref{eq:stacked-record} is at most
\[
 (1-d')qb-qXH/n+O(q^\beta H)
       \le -d' c_- H/n+O(q^\beta H).
\]
Taking roots gives $F_k(e,w)\le e^{-d_0 k}$ for some $d_0>0$.

\paragraph{One word with many changes}
Suppose $e$ has at least $\eta k$ adjacent changes for a fixed
$\eta>0$. In a filling counted by $K_k$ each changed cut has
a vacancy in one of the two physical rows incident to it.
Otherwise these rows retain their different east phases throughout
the rectangle, preventing any tile from crossing the cut.

Among the changed internal cuts of all copies retain at least
$\eta H/5$ at mutual distances of at least five groups, by
selecting from the bottom up. For each retained cut take all
bins whose marked row (for a vertical bar) or lower bin edge
(for a horizontal bar) lies within $2n$ rows of the cut.
These lists are disjoint, have size at most $C_n X$, and contain
every ordinary bin that can supply the required vacancy.
Let $U$ count the lists with no occupied bin. Each such list
requires a distinct exceptional vacancy. Under the independent
law the lists are empty with probabilities at least
$(1+q)^{-C_n X}\ge\delta>0$. Thus
\[
 \mathbb E_{\mathfrak r}e^{-U}
 \le \exp\big(- (1-e^{-1})\delta\eta H/5\big).
\]
By \eqref{eq:stacked-record} we get
$\sum_w K_k(e,w)\le e^{-d_\eta k}$ with $d_\eta>0$ for small $q$.
The analogous bound holds for columns with many changes.

Choose $\eta$ so small that the number of words with fewer changes
is at most
$n\sum_{j\le\eta k}\binom{k}{j}(n-1)^j\le C e^{d_0 k/2}$,
by the binomial bound. In the submatrix where both words have
few changes, the entry estimate bounds row and column sums by
$C e^{-d_0 k/2}$. On rows with many changes use the exponential
row bound and the unrestricted column bound. On the remaining
columns with many changes interchange the bounds. Apply the Schur bound \cite{Schur} to the three parts.
For a nonnegative matrix with maximum row and column sums $R,C$,
Cauchy--Schwarz gives $\sum_i(\sum_j a_{ij}x_j)^2
\le R\sum_{ij}a_{ij}x_j^2\le RC\|x\|_2^2$.
\end{proof}

\section{The leading stacks in a grouped rectangle}
\label{sec:stack-pressure}

Use the rectangle of Lemma~\ref{lem:excursion-norm}.
A hat on a kernel means that each entry is multiplied by $d_s$
for each inward letter $s$ and the second word is then permuted by
$s\mapsto\bar s$. Thus a pure strip gives $B=\mathsf M^X$ by
Section~\ref{sec:background}. Both $B$ and $B^T$ fix $v$ and
have norm at most $r<1$ on $v^\perp$ by
\eqref{eq:short-contraction}.

An excursion interval is a maximal interval of $j\ge2$ groups
connected by active cuts. Call it a simple stack if
$j\le J=\lceil A_0\mathcal L\rceil$ and the union of the
horizontal projections of all crossing tiles has size $n$.
Each active cut in this interval then has one crossing tile,
and all these tiles have the same projection. Call all other
excursion intervals nonsimple.
For the multiplicities and scalar of \eqref{eq:rho}, the binomial
series gives
\begin{equation}\label{eq:stack-pressure}
 b_j=\binom{j+n-3}{n-2},\qquad
 \rho_*=\sum_{j\ge2} b_j q^n u^{-nj}\pi_0^j
       = q^n y\big((1-y)^{-(n-1)}-1\big),
 \qquad y=(u^n+n-1)^{-1}.
\end{equation}

\begin{lemma}[Scalar correction in operator norm]\label{lem:stack-operator}
Fix $C\ge1$ and take $A_0$ sufficiently large.
Allow a nonnegative multiplier of at most $e^{Cj/h}$ per simple
stack of length $j$ and at most $C$ per nonsimple interval. Then
\[
 \|\widehat F_k^{\rm tilted}\|_2
     \le e^{\rho_* Xk}(1+O(q^{n-3/2})).
\]
For the untilted matrix,
\[
 \big\|\widehat F_k-e^{\rho_* Xk} B^{\otimes k}\big\|_2
        =O(q^{n-3/2}).
\]
Even with the allowed multipliers, the part with at least one
nonsimple interval has norm $O(k q^n \mathcal L^{2n^2+1})$.
The part with specified disjoint simple intervals $I$ has norm
at most
\[
 C'\prod_I\big(C' q^{n-1}|I|^{n-2}e^{-\kappa |I|}\big).
\]
Each interval whose horizontal projection is also specified
gains an extra factor $q$. All bounds are uniform in $X,k$
in the stated range.
\end{lemma}

\begin{proof}
By positivity it suffices to use the maximal multipliers.
We treat that case and the untilted case together, writing
$\theta=C$ or $\theta=0$ in the simple stack multiplier.

\paragraph{Individual stacks}
Fix a projection at distance $x$ from the east face,
$0\le x\le X-n$. The $b_j$ depth sequences each leave $n^2$
vacant sites in the footprint. The affected strips must end
at its two sides. Writing $E=e_0e_0^T$ for the projection
onto state zero, the operator is
\[
 S_{j,x}= e^{\theta j/h} b_j q^n u^{-nj}
      \big(\mathsf M^x E\mathsf M^{X-x-n}\big)^{\otimes j}.
\]
The longer free interval has length at least $(X-n)/2\ge c_-/(3q)$.
For such lengths $l$, both $\|\mathsf M^l e_0\|_2$ and
$\|(\mathsf M^l)^T e_0\|_2$ are bounded away from one by
\eqref{eq:short-contraction}, since the projection of $e_0$
onto $v$ has squared norm $\pi_0\to1/n$. The other side
has norm at most one. For some $\kappa>0$ and small $q$ this gives
\[
 \|S_{j,x}\|_2\le C' q^n j^{n-2}e^{-\kappa j},\qquad
 \|S_j\|_2\le \beta_j=C' q^{n-1} j^{n-2}e^{-\kappa j},
 \qquad S_j=\sum_x S_{j,x}.
\]

\paragraph{Nonsimple intervals}
For $j\le J$, record in each physical column which group
boundaries are crossed there, with the upward penetration of
each crossing. At a fixed boundary these data determine all
crossing tiles. Their projections partition each occupied run
from its first column into intervals of length $n$, since no
such tile crosses an end face.

In one column a run of $l$ consecutive crossed boundaries
blocks $l+1$ groups from using any aligned tile there.
The $l$ crossing tiles occupy $nl$ sites, leaving $n$ vacancies
of weight $q$. The depths are nondecreasing, giving $b_{l+1}$
choices. After fixing all column profiles, the unblocked parts
of each strip are pure intervals. A sealed interval gives a
scalar of modulus at most one, an interval meeting one face
gives a vector of norm at most one, and a whole free strip gives
$B$. These follow by fixing every sealed end of $\mathsf M^l$
to state zero for the relevant length $l$, including length zero.
Thus the remaining operator has norm at most one, also counting
the factors $u^{-1}$ per blocked strip column.

Dropping compatibility of runs, the summed weight of nonempty
profiles in a single column is bounded by
\[
 t_j=\exp\left(q\sum_{l=1}^{j-1}(j-l)b_{l+1}\right)-1
      =O_n(q j^n).
\]
Every run of columns with nonempty profiles has length at least
$n$. The sum over all possible single runs is at most
$a_j=Xt_j^n/(1-t_j)$. In a nonsimple interval with only one
run its length is at least $n+1$. Collections with at least two
runs contribute at most $e^{a_j}-1-a_j$ by dropping exclusion. Hence the
norm on this interval, including its multiplier, is bounded by
\[
 C\left(\frac{Xt_j^{n+1}}{1-t_j}+a_j^2 e^{a_j}\right)
                 \le C' q^n j^{2n^2}
\]
since $X=O(1/q)$ and $2n-2\ge n$.
For $j>J$ use Lemma~\ref{lem:excursion-norm}. The face factors
cost $e^{O_n(qj)}$ and leave an exponential bound $C'e^{-c j}$.
For large enough $A_0$ the sum of nonsimple norms over all
lengths and positions is therefore $O(k q^n\mathcal L^{2n^2+1})$.

\paragraph{Products and the scalar contribution}
Splitting at inactive cuts gives a sum over disjoint excursion
intervals, with $B$ on each unused group. Consecutive disjoint
intervals are permitted. The sum of the norms of these tensor
products is bounded by the exponential of the sum of all
individual interval norms. This is bounded uniformly, since
$k\sum_j\beta_j=O(k q^{n-1})=O(1)$ and the nonsimple sum tends
to zero. Singling out one nonsimple interval or the specified
simple stacks proves the restricted estimates.

Let $T$ denote the sum with only simple stacks. Since
$\mathsf M$ and its transpose fix $v$,
\[
 \mu_j=\langle v^{\otimes j},S_j v^{\otimes j}\rangle
       =(X-n+1)e^{\theta j/h} b_j q^n u^{-nj}\pi_0^j.
\]
Replacing every $S_j$ by $\mu_j B^{\otimes j}$ yields
$Z B^{\otimes k}$, where
\[
 Z=\sum_{\mathcal F\text{ disjoint}}\prod_{I\in\mathcal F}\mu_{|I|},
 \qquad \Lambda=\sum_I\mu_{|I|}.
\]
Here $I$ ranges over intervals in the $k$ groups with $2\le |I|\le J$.
A length $j$ loses at most $j$ starts compared with $k$, and
the multiplier differs from one by $O(j/h)$ for $j\le J$. Since $y\le1/n$,
\[
 |\Lambda-\rho_* Xk|\le C'
 \big((X+k)q^n+Xkq^n(h^{-1}+e^{-cJ})\big)=O(q^{n-1})
\]
for $A_0$ large. The Poisson comparison \eqref{eq:poisson} bounds $1-Ze^{-\Lambda}$ by the
sum over groups of the squared incident weights. Each incident
sum is at most $\sum_j j\beta_j=O(q^{n-1})$. Thus
$Z=e^{\rho_* Xk}(1+O(q^{n-1}))$ since $kq^{2n-2}=O(q^{n-1})$.

\paragraph{Centering the interval operators}
Telescope the replacements in each family in a fixed order.
A term of $T-ZB^{\otimes k}$ has a distinguished interval $I$
of length $j$ carrying
\[
 C_I=S_j-\mu_j B^{\otimes j},\qquad \|C_I\|_2\le2\beta_j.
\]
The other intervals form a disjoint family $\mathcal F$ with
union $D$ disjoint from $I$. On $D$ the product has norm at most
$w(\mathcal F)=\prod_{L\in\mathcal F}\beta_{|L|}$, whether or
not a factor has been replaced. Write $B_H$ for the pure product
on $H=(D\cup I)^c$, extended by the identity elsewhere.

Let $Q_I$ be the orthogonal projection off $v^{\otimes j}$
on $I$, also extended by the identity elsewhere. Centering gives
$C_I=Q_I C_I+(1-Q_I)C_I Q_I$. Consequently the absolute matrix
element of this term between unit vectors $f,g$ is at most
\[
 2\beta_j w(\mathcal F)
 \big(\|Q_I B_H f\|_2+\|Q_I B_H^T g\|_2\big).
\]
For fixed $\mathcal F,j$ we claim
\[
 \sum_{\substack{|I|=j\\I\cap D=\varnothing}}
       \|Q_I B_H f\|_2^2
 \le \sup_{d\ge0} j d\,r^{2(d-j)_+}\le C'j^2.
\]
Indeed, decompose the tensor space orthogonally into sectors
indexed by $U$, with factors in $v^\perp$ on $U$ and in
$\mathbb R v$ elsewhere. Every operator in this sum preserves
the sectors. For $d=|U\setminus D|$ at most $jd$ of the intervals
meet $U$, and $Q_I$ kills the sector for all other intervals.
At least $(d-j)_+$ factors in $v^\perp$ lie in $H$, giving the
stated contraction. The same bound holds for $B_H^T g$.

Cauchy--Schwarz over at most $k$ intervals, followed by summation
over families with $\sum_{\mathcal F} w(\mathcal F)=O(1)$, gives
\[
 \|T-ZB^{\otimes k}\|_2\le C'\sqrt{k}\sum_j j\beta_j
                              =O(q^{n-3/2}).
\]
The scalar and nonsimple errors are smaller, and
$\rho_* Xk=O(1)$. This proves the comparison for the untilted
operator and for the maximal multipliers. Entrywise domination
then gives the asserted norm bound for every allowed tilt.
\end{proof}

\section{The contour bound}
\label{sec:peierls}

Fix one contour with its boundary colors. We estimate its
weight before inserting the partition functions of its holes. Write $T$ for the support and
$N=|T|$. All distances between large blocks below use the supremum
norm.

\begin{proposition}[Contour estimate]\label{prop:main-peierls}
For every finite planar contour of Section~\ref{sec:contour-def},
uniformly in the support and all compatible colors,
\begin{equation}\label{eq:main-peierls}
                         \rho(\Gamma)\le q^{aN}
\end{equation}
for some $a=a(n)>0$ once $q$ is small.
\end{proposition}

The bound involves only the size of the support. In particular,
no error proportional to the area of a hole is allowed.

Choose the constants of the regularity test with $\delta<1/100$
and $\eta<1/1000$. Take $c_0$ and then $\gamma$ sufficiently
small as in Lemma~\ref{lem:stepped-ends}. Use $h\in64n\mathbb N$
with $qh\to c_0$ and $m_h=S/h=\lceil B_1\mathcal L\rceil$,
choosing $B_1$ large enough for the mixing and diversity bounds
in Section~\ref{sec:background}. The grouped rectangles below
have both sides between $h/10$ and $2h$. Use $c_-=c_0/20$
and $c_+=4c_0$ in the excursion estimates. The fixed tilts
in \eqref{eq:cut-tilt} below depend only on the geometry and
the regularity constants. Take $A_0$ in $J=\lceil A_0\mathcal L\rceil$
large enough for Lemma~\ref{lem:stack-operator} with those
tilts and for \eqref{eq:rank}.

\subsection{Inserting and then removing a collar}

Let $\mathcal C$ consist of all complementary blocks within
distance five of $T$, so $|\mathcal C|=O(N)$. They carry the
prescribed colors of their components. Two such blocks whose
closed unit neighborhoods meet in $T$ prescribe the same
preliminary label there, by correctness. This also ensures
agreement at diagonal contacts between complementary regions.

Insert the separated blocks of $\mathcal C$ with their rank-one kernels.
The outer normal faces are capped as in the contour definition and
the transverse ones sealed. This changes nothing by
\eqref{eq:capnorm}. We can replace each inserted kernel by actual
fillings of a correct block at cost $1+O(\xi)$, pointwise in
the words, by \eqref{eq:rank}. This operation is possible even in
a hole narrower than the collar, where we insert the whole hole.
All incident assigned labels remain valid. At a residual block
use the real filling and bound its residual probability by
$3\xi$ using \eqref{eq:split}. Write $r_0$ for the number of
residual blocks. Including the factors $(1-\xi)^{-1}$ of the
contour, the accumulated multiplier so far is at most
\[
                  (3\xi)^{r_0}\exp(O(\xi)N).
\]
All parts of the resulting domain are now ordinary physical
packings with the normalization of Section~\ref{sec:background}.
Its outer boundary is at distance at least $4S$ from $T$ for
small $q$.

In every nominal $h$-cell of $T$ apply the regularity test of
Section~\ref{sec:stepped-ends}. Call a large block failed if it
has at least one failed test. Select a maximal set of failed
blocks at mutual distance at least three, with one failed test
specified in each. Write $b$ for their number and $\mathcal B$
for the union of their closed neighborhoods of radius two
(including cells of $\mathcal C$). In particular $|\mathcal B|\le25b$.
The $3S$ squares centered on the selected blocks have disjoint
interiors. The unit neighborhood of each such square lies in
$\mathcal B$, so we can keep it on the original grid. Its
specified test has $W^+$ at distance at least $S/2$ from the
boundary for small $q$, since $S/h\to\infty$. The original
mesh refines $W^+$ into full large rectangles as required
in \eqref{eq:several}.

Set $\mathcal A=T\setminus\mathcal B$. Every block of $\mathcal A$
has a unique regular phase $p$, constant on supremum-connected
components by overlap of the tests. This is a property of the
packing and need not have been put into its preliminary label.
For a horizontal test, say, take a central window well inside
the block. There are at least $c h$ disjoint pairs of rows
with sticks crossing a width at least $h$. On each such pair
the two anchor abscissae differ modulo $n$, and the two adjacent
rows of tiles have the prescribed vertical residue. This last
assertion follows because no tile crosses between the two rows.
For each residue there are therefore at least $c' h^2>3m$
assigned tiles with a different abscissa residue. These witnesses
also exclude any other horizontal label, as they include more
than $m$ tiles of the given vertical residue. Consequently
$g_i$ is either $p$ or $*$ on $\mathcal A$. The same holds
after rotation. In particular all blocks of $\mathcal A$ touching
$\mathcal C$ have the phase prescribed by $\mathcal C$.

Translate each block of $\mathcal A$ by the displacement of
its regular phase as in Section~\ref{sec:background}. Leave
$\mathcal C\setminus\mathcal B$ in its own adjusted squares. These squares
are consistent at all contacts and keep exactly their assigned
marks. Give the remaining physical region to $\mathcal B$.
In addition to the straight $3S$ squares above, it can be cut
into individual large blocks with each side displaced by at most
$n$, up to $O(n)$ by $O(n)$ corner patches. Indeed, away from
the corners use the adjusted side next to any translated square
and the original grid on the other interfaces. Partition the
remaining bounded corner neighborhoods in any fixed manner,
or use individual sites there. This costs at most a constant
per affected corner. No displacement reaches the straight
$3S$ squares.

After using the regular tests to choose the cuts below, we will
drop the tests in $\mathcal A$, retaining their consequences for
the cuts and for the witnesses specified below. All tests retained
as failures are strictly inside the straight $3S$ squares.
At that point each block of $\mathcal C\setminus\mathcal B$ can be summed
with its preliminary requirement and bounded above by
$(1+O(q^{n-1}\mathcal L^C))R$ with $R$ from \eqref{eq:split}.
Correctness along the collar before dropping constraints guarantees
the required grouped and sealed faces. This yields just caps on
remaining normal faces and sealed transverse faces. We call these
interfaces passive. The caps have norm $1+O(q^{n-1}\mathcal L^C)$
per whole face, including all correlations between its letters.
The argument below never splits the norm of one such cap into
the norms of its individual letters.

\subsection{The directed part of the contraction}

Fix a horizontal component of $\mathcal A$ of phase $H_r$.
Transpose the construction for a vertical component. We shall
compose operators from east to west. Their two ends could both
face $\mathcal B$, in which case an operator norm bound alone
would not control contraction against a single vector on the
pair of end words.

In each row of large blocks consider the maximal runs of the
component. If a run ends on the east at $\mathcal B$, set aside
its entire easternmost adjusted block as a \emph{sleeve}.
A run of length one then leaves no directed blocks. A run ending
at a passive cap needs no sleeve. The remaining adjusted squares
form the directed region. Its east ends all face sleeves or
passive caps, and its west ends all face $\mathcal B$ or passive
caps. Each sleeve is a square of side $S$ with a side against
$\mathcal B$, so there are at most $4|\mathcal B|=O(b)$ sleeves
over both orientations. We use Lemma~\ref{lem:stepped-ends}
on each of them with all faces open, imposing any passive
restrictions by positivity.

\paragraph{Constructing the subdivision}
Divide the directed region into nominal $h$-cells. In physical
coordinates the nominal vertices are $(ih,jh+a_r)$.
Exterior vertical sides stay at $ih$, and exterior horizontal
sides stay at $jh+a_r$ with $j$ a multiple of $m_h$.
Assign a level $y_{ij}$ at every incident vertex. Fix
$y_{ij}=jh+a_r$ if the vertex is on the boundary of the directed
region and $j$ is a multiple of $m_h$. This fixes all vertices
on horizontal exterior sides and every change of neighbors along
a vertical exterior side at a large-block boundary.
At the other vertices choose a level congruent to $r$ modulo
$n$ in
\[
 jh+\begin{cases}
 [h/8,h/4] & i\text{ even},\\
 [h/2,5h/8] & i\text{ odd}.
 \end{cases}
\]
Require a sealed cut at this level across the incident columns
of cells, including all possible displacements of their sides
specified below. Stop at the exterior of the directed region.
Each such vertex has an incident directed cell in nominal row
$j$, since otherwise it would lie on a horizontal exterior
side. The nine-by-nine test window of the corresponding cell
on the original grid spans the required width. Its crossing
sticks supply at least $ch$ possible levels by Section~\ref{sec:stepped-ends}, including
at a straight vertical boundary.

For each internal vertical seam segment from $y_{ij}$ to
$y_{i,j+1}$ choose an abscissa
$x_{ij}\in ih+[h/8,h/4]$ at which every crossing tile is
aligned with $H_r$. Exterior segments stay at $ih$ with the
prescribed passive masks or arbitrary masks against a sleeve
or $\mathcal B$. Join consecutive segments by horizontal steps
at their common level. To obtain an internal segment it suffices
that the two adjacent physical columns be vacancy-free along
it. At least one endpoint is a variable, sealed level, since
fixed levels on one seam are separated by at least $S$. Thus
the grouping propagates along both clean columns from that
endpoint. All candidate columns along the segment lie in the
test window of an incident cell in row $j$. Vacancies rule out
at most $2\delta h$ abscissae, leaving at least $ch$ choices.

Take each maximal vertical run of directed cells in a nominal
column $i$. Split the slab between its two sides at the sorted
union of their levels $y_{ij},y_{i+1,j}$, counting equal levels
once. Both sides are straight between consecutive levels, and
the end levels on both sides agree with the prescribed ends of
the run. A change of incidence from an internal seam to an
exterior one occurs only at a fixed level. On every horizontal
line between levels, neighboring slabs therefore share the same
seam and their intervals concatenate in order between the fixed
exterior endpoints. This proves exact coverage, including at
steps. See Figure~\ref{fig:cuts}. Within a slab the two parity
bands separate distinct levels of the same nominal row by at
least $h/8$, also in comparison with a fixed level. Levels of successive
rows are separated by at least $3h/8-O_n(1)$. Each side of
every rectangle is between $h/10$ and $2h$ for small $q$.
All heights are multiples of $n$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=2.26cm,y=1.65cm,font=\small]
 \fill[sea!5] (0,0) rectangle (3,3);
 \fill[navy!11] (3,0) rectangle (5.19,3);
 \fill[ochre!17] (5.19,0) rectangle (5.78,3);
 \draw[navy!35,densely dotted] (0,1)--(3,1) (0,2)--(3,2);
 \foreach \i in {1,2}{\draw[navy!35,densely dotted] (\i,0)--(\i,3);}
 \draw[navy,thick] (0,0) rectangle (5.78,3);
 \draw[navy,thick] (1.14,0)--(1.14,1.57)--(1.24,1.57)--(1.24,2.54)--(1.15,2.54)--(1.15,3);
 \draw[navy,thick] (2.25,0)--(2.25,1.18)--(2.13,1.18)--(2.13,2.24)--(2.23,2.24)--(2.23,3);
 \draw[navy,very thick] (3,0)--(3,3);
 \draw[navy,thick] (5.19,0)--(5.19,3);
 \draw[sea,thick] (0,1.24)--(1.14,1.24) (1.14,1.18)--(3,1.18)
  (0,1.57)--(2.13,1.57) (2.13,1.61)--(3,1.61)
  (0,2.16)--(1.24,2.16) (1.24,2.24)--(3,2.24)
  (0,2.54)--(2.23,2.54) (2.23,2.60)--(3,2.60);
 \foreach \i in {.57,1.7,2.59}{
  \draw[->,navy,very thick] (\i+.24,.62)--(\i-.24,.62);}
 \node[align=center,navy] at (4.095,1.52) {one whole\\adjusted block};
 \node[ochre] at (5.485,1.52) {$\mathcal B$};
 \node[sea] at (1.5,3.24) {directed rectangles};
 \node[navy] at (4.095,3.24) {sleeve};
 \draw[->,navy,very thick] (3.45,.62)--(2.96,.62);
\end{tikzpicture}
\caption{A run ending at $\mathcal B$. The two sides of each
directed slab contribute alternating levels on the nominal
mesh (dotted). The sleeve supplies the entire eastern input.
Lengths and numbers of bands are schematic.}
\label{fig:cuts}
\end{figure}

\paragraph{Open faces}
Only fixed levels can have unsealed horizontal segments.
As these lie at large-block heights, each rectangle has at
most one potentially open horizontal face. Keep all passive
transverse faces sealed. A fixed level can also extend across
a neighboring slab, including a horizontal step. If the vertex
is incident to a passive block, the whole extension is sealed.
Indeed every tile meeting it has its mark within one block
of that passive block, since each point of the extension is within
$2h$ of the vertex and $2h+O_n(1)<S$. All these blocks have preliminary
label $H_r$. The level is a transverse side of their adjusted
grid. Aligned tiles cannot cross it and the stack margins
exclude misaligned crossings.

Allow arbitrary masks on all other fixed horizontal cuts and on
vertical faces against sleeves or $\mathcal B$. Call a rectangle
with any such face or part of a face a \emph{boundary rectangle}.
Each lies within $O(h)$ of a sleeve or $\mathcal B$, since every
fixed level originates at a boundary vertex. There are
$O(bm_h^2)$ such rectangles by the side bounds and disjointness.
In particular passive boundary length alone incurs no such cost.

\paragraph{Bound on a boundary rectangle}
Use the east face as input and the west face as output.
Distribute the letters of the possibly open horizontal face
arbitrarily between inputs and outputs. With one vertical word
fixed and the other horizontal face sealed, we have prescribed
initial letters on every row and column. By
Lemma~\ref{lem:two-face-record}, summing \emph{both} remaining
words of a rectangle $R$ costs at most
\[
     \exp\{q |R|/n^2+Cq^{\beta}h\}
\]
before normalization, for some $\beta>0$. Indeed the ordinary
bin factor is at most $(1+q)^{|R|/n^2}$ and any incomplete
outer cells are covered by the fringe estimate. Reflections
allow either choice of the fixed vertical word. Thus the same
bound holds for every row and column sum, since fixing any
further letters can only decrease the sum.
The logarithm of $u^{|R|/n}$ differs from $q|R|/n^2$ by
$O_n(q^2 h^2)=O_n(1)$. The extra area normalization only
improves the estimate, and the vertical face multipliers
$d_s^{1/n}$ cost $e^{O_n(qh)}$ in total. The Schur bound
therefore gives normalized operator norm at most
$\exp(Cq^{\beta}h)$, decreasing $\beta$ if necessary.

\subsection{Paying for the choice of cuts}

Call the other directed rectangles \emph{grouped}. Each has two
sealed horizontal sides and two vertical sides carrying aligned
tiles. Its height is $nk$ and its width $X$ with
$c_-\le qX\le c_+$ and $k\le c_+/q$. In the normalization of
Section~\ref{sec:background}, Lemma~\ref{lem:stack-operator}
gives operator norm at most $1+O(q^{n-3/2})$, including the
tilts allowed there. We show that these tilts pay for the
choices of cuts.

Fix the large-block data, including the selected failures and
the regular phases on $\mathcal A$. Sample all variable levels
independently and uniformly in the prescribed residue and bands.
Test sealing across the incident slabs for all possible offsets,
stopping at the boundary of the directed region. Then sample
the internal abscissae independently and uniformly in their
intervals. Test only alignment of the crossing tiles. For a
packing giving the fixed data, the stick and clean-column
counts above show that each test succeeds with conditional
probability at least $p_0>0$, given any previous successful
choices.

For each variable $v$ let $L_v$ count the candidate coordinates
at which a misaligned tile crosses a possible tested portion
of the cut, allowing all choices of its endpoints. These
portions lie within $4h$ of its nominal vertex or segment.
An aligned tile cannot cross a horizontal group boundary, so
for either type of variable the conditional failure probability
is at most $\min(1-p_0,C L_v/h)$. If $P$ denotes the probability
that all tests succeed for this packing, we have
\[
           -\log P\le C\sum_v\min(1,L_v/h),
\]
using $-\log(1-x)\le x/p_0$ for $0\le x\le1-p_0$.

For \emph{every} successful subdivision the last bound is at most
\begin{equation}\label{eq:cut-tilt}
        H=C b m_h^2 + C\,N_{\rm ns}
                        +\frac{C}{h}\sum_{\rm simple}j ,
\end{equation}
where $N_{\rm ns}$ counts nonsimple intervals and the sum runs
over simple stacks, all in grouped rectangles. Indeed, charge
a constant for each variable whose $4h$ neighborhood meets a
boundary rectangle, a sleeve or $\mathcal B$. There are
$O(bm_h^2)$ such variables by the nominal mesh. Elsewhere any
offending tile meets a grouped rectangle and cannot cross its
faces. No misaligned tile can enter from a passive end.
Each grouped rectangle meets only a bounded number of these
neighborhoods.
For a rectangle with a nonsimple interval use the constant bound
for all of them. In the others each simple stack of length $j$
rules out at most $C_n j$ coordinates, proving \eqref{eq:cut-tilt}.

Thus $e^H\ge P^{-1}$ on success, even though $H$ can depend on
the choices. Averaging $\mathbf 1_{\rm success}e^H$ gives at
least one for each packing. The sampling law is common to all
packings with the fixed data. We may therefore bound their
weight by the average of the tilted sums. For each subdivision
retain the mask and sealing restrictions, the collar requirements
used to recover the caps, the specified failures in the $3S$
squares and the local witnesses below. Drop the remaining
constraints. This avoids any fixed cost per regular window.

\subsection{Witnesses for failure of the preliminary label}

Consider a block $i$ of $\mathcal A$ with $g_i=*$ at distance at least
four from $\mathcal B$ (distance infinite if $\mathcal B$ is empty).
Call it a witness block. Each sleeve is adjacent to $\mathcal B$,
and every boundary rectangle lies within $O(h)$ of a sleeve or
$\mathcal B$. Thus all directed rectangles meeting the
adjusted witness block or its $2h$ neighborhood are grouped.
There are $O(m_h^2)$ of them, and they contain all its assigned
misaligned tiles. The diversity condition already holds. At
least one of the following alternatives is necessary.
\begin{enumerate}
\item One of these rectangles contains a nonsimple interval.
\item A simple stack has a footprint touching the $3n$ margin
of the adjusted block, or extending across the boundary while
meeting the block.
\item Two simple stacks meeting the block use a common group.
\end{enumerate}
Indeed, every assigned misaligned tile lies in a unique interval.
In the absence of the first two alternatives the intervals
accounting for these tiles consist of entire simple stacks
strictly inside the block with the required margins. All tiles
there have their marks there. If the third alternative also
fails this is exactly the preliminary requirement.
In the second alternative one can use the larger event that
the footprint comes within distance $4n$ of a side.

Each of the three alternatives costs at most $O(q^{n-1}\mathcal L^C)$
after summing the local choices. For the first use
$k q^n\mathcal L^{2n^2+1}=O(q^{n-1}\mathcal L^{2n^2+1})$
in Lemma~\ref{lem:stack-operator}, with $k=O(h)$ groups in a
rectangle. For the second, a stack of a given length near a
horizontal edge has only $O_n(j+1)$ group starts. Its norm
summed over $x$ is $O(q^{n-1}j^{n-2}e^{-\kappa j})$ per
start. Near a vertical edge it has $O_n(1)$ abscissae and
$O(h)$ group starts per rectangle, and the norm at a given
abscissa gains an extra factor $q$. For the third, within one
rectangle the excursion intervals have disjoint groups. For
two rectangles the number of pairs of intersecting group ranges
of lengths $j,j'$ is at most $C h(j+j')$. Apply the two
restricted norms, giving $O(h q^{2n-2})$ after summing the
lengths. This is $O(q^{2n-3})=O(q^{n-1})$, including at $n=2$.
These bounds apply to restricted positive tensors and include the tilt of
\eqref{eq:cut-tilt}. The extra division by $e^{\rho_* X k}$
can only improve these restricted estimates.

Take a maximal subfamily of witness blocks at mutual distance
at least four, of cardinality $w$. Their possible rectangle lists
are disjoint. The total factor from these restrictions is therefore
at most $(C q^{n-1}\mathcal L^C)^w$ in the product of the operator
bounds, allowing $1+O(q^{n-3/2})$ at all other grouped rectangles.
There is an absolute $C_1$ with
\begin{equation}\label{eq:cover}
                       N\le r_0+C_1(b+w).
\end{equation}
In fact only a bounded number of sites per chosen failed block
are within distance five of $\mathcal B$. Farther away, an
incorrect block has a preliminary failure in its closed
neighborhood, because all the regular phases there coincide and
match any passive neighbors. Each such failure is within three
steps of a selected witness. A correct block of $T$ must be
residual. This proves \eqref{eq:cover}.

\subsection{Contraction and summation}

\paragraph{Composition}
Represent every nontrivial internal connection by the
physical index at each site of its edge. Matching the two
penetrations uses a permutation of norm one. Dropping
additional compatibility constraints at junctions gives
an upper bound by nonnegativity. Every packing contributes, and compatible local data specify it uniquely. Indeed the occupied
intervals and the associated row and column words determine
every tile.

The directed contact graph of disjoint rectangles with
arrows from east to west and south to north is acyclic.
For a proof, reflect the horizontal coordinate, so that
the arrows now point east and north, and fill gaps in a
bounding box by unit rectangles. Process rectangles keeping
the processed union a southwest order ideal in the box.
Among the remaining rectangles whose whole south edge
is processed or exterior, choose $R$ with leftmost west
edge. Such rectangles exist by looking at a lowest
remaining site. If $R$ has an unprocessed neighbor $A$
on its west edge, the bottom of $A$ is at least that of
$R$ by the order ideal property. Follow successive
unprocessed south neighbors starting at $A$. They stay
west of $R$, since otherwise they overlap it. Their
bottoms are at least the bottom of $R$, by the same
ideal property, and strictly decrease. Thus the chain
ends at an eligible rectangle strictly west of $R$,
a contradiction. Adjoining $R$ preserves the order
ideal, proving the claim. Deleting the auxiliary unit
rectangles leaves the desired ordering.

Direct each internal vertical connection from east to west
and each internal horizontal connection from south to north.
On exposed horizontal segments take indices facing sleeves as
inputs and those facing $\mathcal B$ as outputs. The boundary
rectangle bound permits either choice on each segment. Exposed
east faces receive inputs from sleeves or passive caps, and
exposed west faces give outputs to $\mathcal B$ or passive
caps. The horizontal connections of a vertical component obey the
transposed rule. In the order just proved, each operator acts on its
incoming indices tensored with the identity on the other
current indices, retaining any exposed outputs. The operator
norm of the directed region is therefore at most the product
of the local bounds.

\paragraph{Whole faces and vectors}
Each passive normal face is opposite one nominal large block.
If that block is directed, the displacements agree, so the
whole face supplies only inputs or only outputs, however many
rectangles meet it. Representing a group letter by $n$ identical
physical letters is isometric. Keep the entire cap as a single
vector. If the opposite block belongs to $\mathcal B$, every
diagonally incident adjusted square outside $\mathcal B$ has the
displacement of the passive block. Thus none takes any part of
that face. Contract a cap facing a sleeve or $\mathcal B$ into
the corresponding vector. This includes a west cap on a
one-block run set aside as a sleeve.

On a directed rectangle use the face multiplier $d_s^{1/n}$
per physical letter on the two vertical sides. The multipliers
cancel on internal joins since $d_s d_{\bar s}=1$, and give the
prescribed normalization at passive caps. At a vertical join
to a sleeve or $\mathcal B$, give that piece the reciprocal
multiplier. At a direct join of a passive cap to either such
piece include the normal face multiplier on the piece as in
Section~\ref{sec:contour-def}. Transpose these rules in vertical
components. The cost is $e^{O_n(q)}$ per physical letter, hence
$e^{O_n(qS)}=\exp(o(h))$ per sleeve or block of $\mathcal B$.

By Lemma~\ref{lem:stepped-ends} each sleeve and each ordinary
large block of $\mathcal B$ has Euclidean norm $\exp(o(h))$
or less over all its open indices. Indeed the sleeves are
squares, and the other blocks have sides displaced by at most
$n$ with only bounded corner changes. Every row or column
interval outside the corner exceptions has length at least
$S-O_n(1)$. Separate bounded corner patches cost a constant
each. For each selected $3S$ square the bound with its specified
failure is $\exp(o(h)-\kappa h)$. The extra division by
$e^{\rho_* |D'|/n}$ on each piece only improves these estimates.

Contract the sleeves with one another, and separately contract
the pieces of $\mathcal B$ with one another. In each family
merge two tensors by summing over \emph{all} their common
indices at once. Cauchy--Schwarz in those indices, followed by
summation of squares over the remaining indices, bounds the
Euclidean norm by the product of the two norms. Iterate and
attach the respective passive caps by the same inequality.
In particular a cap facing several pieces of $\mathcal B$ is
attached after merging those pieces.

Supply the sleeve vector and the incoming cap vectors to the
directed operators, retaining all sleeve-to-$\mathcal B$
indices by the identity. Pair the output with the vector from
$\mathcal B$ and the remaining caps by Cauchy--Schwarz.
Distinct regular components have no interface. We use the
tensor product of their directed operators, including the
transposed ones, with an empty directed region contributing
the identity. This also covers singleton runs and avoids
taking any trace of a directed operator.

\paragraph{Summing the costs}
There are $O(Nm_h^2)$ grouped rectangles and $O(N)$ passive
caps. Their unrestricted errors, together with the collar
and normalization errors, have total logarithm at most
\[
      O\big((q^{n-3/2}m_h^2+q^{n-1}\mathcal L^C+\xi)N\big)=o(1)N.
\]
The $O(bm_h^2)$ boundary rectangles, including those against
sleeves, and the first term in \eqref{eq:cut-tilt} cost at most
\[
       \exp\{C b m_h^2(q^\beta h+1)\}=\exp(o(h)b),
\]
since $m_h=O(\mathcal L)$ and $\beta>0$. The $O(b)$ sleeves
and pieces of $\mathcal B$ together cost
$\exp\{o(h)b-\kappa hb\}$ including the face multipliers.
These bounds are uniform in the subdivision and survive averaging.

Preliminary labels, residual sites, regular colors, selected
witness blocks and selected failed blocks have at most $C^N$
choices. Specifying one failed test in each selected block
costs at most $m_h^{2b}=\exp(o(h)b)$. Including the choices
of counts, the resulting bound summed over records is at most
\[
 C^N\max_{r_0,b,w}
 \exp\{o(1)N+o(h)b-\kappa h b\}
               (3\xi)^{r_0}(C q^{n-1}\mathcal L^C)^w ,
\]
where the maximum is over counts satisfying \eqref{eq:cover}.
Since $h\asymp q^{-1}$ and $\xi=q^{n-1}\mathcal L^{C_*}$,
the factors per unit of $r_0,b,w$ are each at most
$q^{(n-1)/2}$ for small $q$. By \eqref{eq:cover} a smaller power per block
absorbs $C^N\exp(o(1)N)$ and proves \eqref{eq:main-peierls}.
We record two consequences. A contribution with at least one
selected failed block is at most $C^N e^{-\kappa h/2}$.
For a nonempty support without such a block, either $r_0\ge1$
or $w\ge1$. In particular
\begin{equation}\label{eq:one-contour}
     \rho(\Gamma)\le C^N q^{n-1}\mathcal L^C
\end{equation}
for every nonempty contour. This sharper estimate for bounded
$N$ will only be used in Section~\ref{sec:corrections}.\qed

\section{From the contour bound to the Gibbs states}\label{sec:block-assembly}

The block assignment is invariant under translations by whole
blocks. It need not respect unit translations. We first construct
a state for a color of maximal pressure and recover the remaining
symmetries in Section~\ref{sec:periodic-classification}.

\subsection{A comparison for all exterior colors}

We use the stability truncation of Pirogov--Sinai theory, following \cite[Sections~1.7--1.8]{Zah} and \cite[proof of Theorem~3.1]{BI}. For each color
$p$ consider the gas of contours with exterior color $p$, with all fillings summed at fixed support and colors.
Require only that the supports have mutual supremum distance at least two.
In particular a nested contour has exterior color $p$ regardless of
the surrounding hole color. Its partition function $\Xi'_p(\Omega)$
uses filled supports contained in $\Omega$. In increasing order of
filled volume define the activities
\[
 K'_p(\Gamma)=\min\left\{ e^{-\tau |T|/2},\,
 \rho(\Gamma)\prod_F\frac{\Xi_{p_F}(I_F)}{\Xi'_p(I_F)}
                         \right\},
 \qquad \tau=a\log(1/q).
\]
Each $I_F$ has smaller volume. Summing first inside the external
contours gives a factor $\prod_F\Xi'_p(I_F)$ per such contour.
Bounding its activity by the second entry cancels the denominators
and gives $\Xi'_p\le\Xi_p$. When all cutoffs for $p$ are inactive,
the two partition functions and the two laws of the external
contours agree.

We use the elementary small-activity estimate
\begin{equation}\label{eq:gas-pressure}
 \big|\log\Xi'_p(\Omega)-f_p|\Omega|\big|\le \epsilon|\partial\Omega|,
 \qquad 0\le f_p\le\epsilon,\qquad
 \epsilon=C e^{-c\tau}.
\end{equation}
For completeness, first allow any support contained in $\Omega$,
irrespective of its holes. Adding a site $x$ in lexicographic order
has log increment equal to minus the log probability that $x$ is uncovered
by supports in the newly enlarged set. This is $O(e^{-c\tau})$
since a specified compatible collection has occurrence probability
at most the product of its activities, and at most $C_0^j$
contours of size $j$ have a given site in their support. The latter
bound follows by walking a rooted spanning tree twice and recording
one of finitely many colors per complementary component. If two
lexicographic past domains agree in a ball of radius $d$ about $x$,
their increments differ by $O(e^{-c\tau}e^{-c d})$. To see this,
take independent gas samples and join supremum-adjacent or overlapping
supports in their union. Swap the component meeting $x$ between
the samples if it stays inside the common ball. This preserves the
joint weight and switches the occupation indicator at $x$. Any
failure requires a path of supports from $x$ to distance $d$.
The total probability is bounded by summing products of activities
over such chains, with two choices of sample for each member.
At each step there are at most $9j$ choices of contact site after
a size-$j$ support. The sum of sizes is at least $d/2$.
Absorbing these factors in $e^{\tau j/4}$ proves the stated decay.
There is therefore a common infinite-past increment $f_p$, by
translation invariance and Cauchy convergence. Summing the boundary
errors gives \eqref{eq:gas-pressure} for the unrestricted-hole gas, since at most
$C(d+1)^2|\partial\Omega|$ sites are within distance $d$ of its
boundary. Forbidding supports whose holes protrude outside
$\Omega$ changes the log by at most the sum of their activities,
also $O(e^{-c\tau}|\partial\Omega|)$, because each omitted
support lies within its diameter of the boundary.

\paragraph{An estimate at every nesting depth}
Set $f=\max_p f_p$ and $a_p=f-f_p$. We will prove
\begin{equation}\label{eq:stable}
 \Xi_p(\Omega)\le \exp\{f|\Omega|+2\epsilon|\partial\Omega|\}.
\end{equation}
To control exceptional components in arbitrary periodic states,
write $D(T)=1+\operatorname{diam}_\infty(T)$. For an integer $R\ge1$
multiply the bare weight of every contour with $D(T)\ge R$,
including nested contours, by $e^{\theta|T|}$, where $\theta=\tau/8$.
The resulting partition function satisfies
\begin{equation}\label{eq:tilted}
 \Xi_p^{[R]}(\Omega)\le
 \exp\{(f+\delta_R)|\Omega|+2\epsilon|\partial\Omega|\},
 \qquad \delta_R=C e^{-c\tau R}.
\end{equation}
With $R=\infty$ and $\delta_\infty=0$ this is \eqref{eq:stable}.

Induct on $|\Omega|$ simultaneously for all $p,R$, starting with
the empty set. By \eqref{eq:stable} in the holes and \eqref{eq:gas-pressure}, the second entry in
the minimum for any candidate external contour is at most
\[
 \rho(\Gamma)\exp\{a_p|\mathcal V(\Gamma)|+C\epsilon |T|\}.
\]
Here we used the boundary estimate of Section~\ref{sec:contour-def}.
By \eqref{eq:main-peierls} the cutoff is inactive if
$a_p|\mathcal V(\Gamma)|\le\tau|T|/4$.

Fix the family $\mathcal D$ of external contours satisfying
\[
 D(T)\ge R\qquad\text{or}\qquad
 a_p|\mathcal V(\Gamma)|>\tau |T|/4 .
\]
For every remaining external contour the cutoff is inactive
and the extra factor is absent throughout its interior, since
a nested support lies in the bounding rectangle of its parent.
Thus summing over these remaining contours and their interiors
costs at most $\Xi'_p(\Omega_0)$ with
$\Omega_0=\Omega\setminus\bigcup_{\Gamma\in\mathcal D}\mathcal V(\Gamma)$.
Indeed each such external weight times its interior sums equals
the gas weight times the gas interior sums. We can drop the
exclusions from adjacency to $\mathcal D$.

Apply \eqref{eq:gas-pressure} on $\Omega_0$ and the induction hypothesis at the same
$R$ in the holes of $\mathcal D$. The added boundary costs at most
$C\epsilon |T|$ in the logarithm for each fixed contour. Even after
including $\theta |T|$, \eqref{eq:main-peierls} leaves at least $\tau |T|/2$ of decay.
Dividing by the right side of \eqref{eq:tilted} gives the upper bound
\[
 \sum_{\mathcal D}
 e^{-(a_p+\delta_R)|\Omega_0|}
          \prod_{\Gamma\in\mathcal D}e^{-\tau|T|/2},
\]
where we need only require disjoint filled supports in $\Omega$.

There are at most $C_1^j$ contours of size $j$ whose filled support
contains a specified site $x$, by rooting within distance $j$ of
$x$. The first selection criterion implies $j\ge R$ since
$D(T)\le j$. The second gives $j\ge c\tau/a_p$ by
$|\mathcal V|\le Cj^2$. Thus the total
weight of selectable contours covering $x$ is at most
\[
 C_2e^{-c_2\tau R}+ C_2e^{-c_2\tau^2/a_p}
       \le 1-e^{-(a_p+\delta_R)} ,
\]
with zero terms for $R=\infty$ or $a_p=0$, respectively.
For the last inequality use $0\le a_p\le\epsilon$, choose the
constants in $\delta_R$ so the two terms are bounded by
$\delta_R/2$ and $a_p/2$, and take $\tau$ large. A site left
uncovered costs $e^{-(a_p+\delta_R)}$. At any specified site,
sum over leaving it uncovered or choosing the unique filled
support covering it. Iterating on the remaining sites bounds the
sum by one. This proves both assertions.

\subsection{A pure state for a maximizing color}

Fix $p$ with $f_p=f$. All its cutoffs are inactive. In the actual
ensemble the probability that specified distinct contours are
all external is bounded by
\begin{equation}\label{eq:outer}
             \prod_{\Gamma}K'_p(\Gamma)
                \le \prod_{\Gamma}e^{-\tau|T(\Gamma)|/2}.
\end{equation}
Indeed the external laws agree, and deleting the specified
contours from the gas leaves a sum at most $\Xi'_p(\Omega)$.
By the preceding count a given site belongs to an external
filled support with probability $O(e^{-c\tau})$. Every site outside all external filled supports is separated
of color $p$.

\paragraph{A stochastic repair}
The comparison has a resampling interpretation in the spirit of
\cite{He}. In a square prescription fix an external contour
$\Gamma$ and keep the data beyond $\mathcal V(\Gamma)$ and its
outer one-block collar, including the fragments crossing the far
edge of the collar. Keep the collar separated of color $p$.
By Lemma~\ref{lem:cut}, after a common exterior factor is removed,
the mass with the specified contour is
$\rho(\Gamma)\prod_F\Xi_{p_F}(I_F)$. Require instead separation of
color $p$ throughout $\mathcal V(\Gamma)\setminus\bigcup_F I_F$.
This gives mass $\prod_F\Xi_p(I_F)$, since each point outside $I_F$ can
reach infinity without visiting $I_F$, by the collar argument
of Section~\ref{sec:contour-def}. The retained data determine whether
any outer support encloses $\mathcal V(\Gamma)$.

Draw from the normalized second law at these retained data.
This samples the $I_F$ independently with their new caps, then
the free edges between separated blocks with law $V(a)V(\bar a)$,
then the separated interiors at their words, including the collar.
The mass ratio is $K'_p(\Gamma)$. Hence the mass sent into any
event is at most $e^{-\tau |T|/2}$ times its probability. On
projection to packings the input weight includes the conditional
probability of the specified marked contour.

\paragraph{Exchange through a common collar}
Use the original grid and markings in two independent torus
prescriptions of exterior color $p$. We allow any finite domains
whose complements are nearest-neighbor connected. Requiring all
outside blocks to be separated of color $p$ realizes $\Xi_p$ there,
since every support in the domain has its entire filled support
there. Take the tori large enough to work in planar coordinates.
Call a site failed if it is not separated of color $p$ in at least
one copy. Each failure lies in an external filled support of one
of the two copies.

Let $Q$ be a box in the common interior and $B$ the
supremum-connected component containing $Q$ in the union of
$Q$ and the failures. Write $Q^{+R}$ for the closed supremum
neighborhood of radius $R$. Whenever $Q^{+(R+4)}$ is in the
common interior, for integers $R\ge1$ we have
\begin{equation}\label{eq:exchange}
        \Pr(B\not\subset Q^{+R})\le C |Q|e^{-c\tau R}.
\end{equation}
Indeed escape requires a chain of distinct touching or overlapping
filled supports starting within one step of $Q$, with sum of
support sizes at least $R$. Each member of size $j$ has diameter
at most $j-1$ and offers at most $Cj^2$ choices of the next contact
site. For each contact site there are at most $2C_1^j$ choices
including the copy. The number of chains grows at most
exponentially in the sum of sizes, including compositions of that
sum, apart from a factor $O(|Q|)$ for the start. Apply \eqref{eq:outer} in
each independent copy.

For related exchange arguments see \cite[proof of Theorem~1]{swap}, \cite[Chapter~8]{Shef} and \cite[Section~8]{HP}.
On success fix $B$ and put
$U=B^{+1}\setminus B$. All of $U$ is separated of color $p$
in both copies. Fix the data beyond $B\cup U$ and the tiles
crossing its outer boundary. Sum over $U$ with its required
outcomes, leaving free the two fillings of $B$ and their boundary
words. By Lemma~\ref{lem:cut} the two interior weights use identical
caps. Each changed word faces $B$ along a whole side of a $p$-adjusted
square, even when a block in $U$ faces $B$ on both sides.
Thus the product weight is invariant under interchanging the
two fillings, including their markings and incident words.
The event defining $B$ is preserved because the union of failures
inside $B$ is unchanged and the common collar prevents further
connections.

Let $F$ be a physical observable of norm at most one supported in
$Q$ with a two-block buffer. The exchange on success and \eqref{eq:exchange}
give
\[
 |\mathbb E_1F-\mathbb E_2F|\le 2C|Q|e^{-c\tau R}.
\]
The same bound holds for $|\operatorname{Cov}(F,G)|$ in a single
prescription when $\|G\|_\infty\le1$ and $G$ is supported outside
$Q^{+(R+4)}$. Indeed take identical laws and multiply the
difference of the two copies of $F$ by $G$ in the first copy,
which is unchanged by the exchange.

Thus all these prescriptions have the same local limit $\mu_p$
as the distance to the boundary tends to infinity. Translating
boxes by whole blocks proves $S\mathbb Z^2$-invariance. The original
DLR equations pass to the limit by finite range and the exterior
conditioning of Section~\ref{sec:contour-def}. The covariance
bound passes first to cylinder events and then, by approximation,
to the entire outside sigma field. Every physical tail event is
therefore independent of every local event, so the tail is trivial
and $\mu_p$ is extremal among all Gibbs measures \cite[Chapter~7]{Geo}.

\paragraph{Physical order}
Suppose $p=H_r$. A block outside the external filled supports has,
at its two words, the stack and strip law of
Section~\ref{sec:background} conditioned on diversity. Indeed
the separation probability depends only on the words once
correctness holds. Before the diversity test a given group is
touched by a stack with probability at most $C S q^n\mathcal L^C$,
by summing \eqref{eq:stackratio} over the $O(S\mathcal L^C)$
possible stacks meeting that group.
On an untouched strip the vacancy probability at any fixed
column is at most $Cq$, by inserting the entry $q/u$ between
bounded transfer powers and dividing by the uniformly positive
full bridge entry. Conditioning on diversity costs at most a
factor of two for each of the events of disturbance and of
vacancy without disturbance. The bounds hold for every pair of
words. Together with \eqref{eq:outer} they give, uniformly in physical sites $x$,
\[
 \mu_p(x\text{ is covered by a tile of lower row }r\bmod n)
 \ge 1-\delta_q,\qquad
 \delta_q=C\big(q+Sq^n\mathcal L^C+e^{-c\tau}\big)=o(1).
\]
The transposed argument applies to $V_r$.

\section{Classification of the periodic Gibbs measures}
\label{sec:periodic-classification}

Let $\nu$ be invariant under a finite-index subgroup of lattice
translations and satisfy the hard-square DLR equations. Augment
it using an independent uniform random variable at each block to
implement \eqref{eq:split}. We keep the notation $\nu$ for this
law. Intersecting the period group with $S\mathbb Z^2$ gives
periodicity on the block lattice.

\subsection{The exterior color}

Write $B_L=[-L,L]^2$ in block coordinates. Let $X_R(x)$ indicate
that $x$ belongs to an exceptional component with $D(T)\ge R$,
including infinite components. This is local for fixed $R$.
Explore from $x$ until the component reaches distance $R$ or
is fully known.

For any nonnegative observable $Y$ of the tiling and uniforms in
$B_{L-5}$ we have
\[
   \mathbb E_\nu Y\le e^{C_q L}\mathbb E_{p,L}Y ,
\]
where the right side uses the torus prescription in $B_L$ with
a maximizing exterior color $p$. To see this, integrate the
uniforms used by $Y$ and enclose its physical dependence set
in an anchor square with margin greater than $n$ still inside
the unconditioned part. For any exterior packing, both the
partition sum and the numerator with $Y$ inserted lie between
their free values and those values divided by $(1+z)^b$, where
$b=O_q(L)$ counts the anchors in the boundary layer of width $n$.
Indeed deleting that layer preserves $Y$ and makes any free
packing admissible. The comparison follows by the DLR equations.

Use $Y=\exp(\theta\sum_{x\in B_{L-R-10}}X_R(x))$ for $L>R+10$.
Its torus expectation is at most $\Xi_p^{[R]}(B_L)/\Xi_p(B_L)$
because the tilt counts the entire support of each qualifying
component. Apply \eqref{eq:tilted} in the numerator and \eqref{eq:gas-pressure} in the denominator.
Jensen's inequality gives
\[
 \theta \sum_{x\in B_{L-R-10}}\mathbb E_\nu X_R(x)
       \le \delta_R|B_L|+O_q(L).
\]
Dividing by $|B_L|$ and letting $L\to\infty$ yields
\begin{equation}\label{eq:components}
 \overline{\nu(X_R(x)=1)}\le\delta_R/\theta ,
\end{equation}
where the bar denotes a period average in block coordinates.
Hence there is almost surely no infinite exceptional component.
A component of diameter $j-1$ whose filled support contains $x$
has a support site
within distance $j$ of $x$. The period-averaged probability of
belonging to a filled support with $D(T)\ge R$ is thus at most
\begin{equation}\label{eq:surround}
 \sum_{j\ge R}(2j+1)^2\delta_j/\theta\le C e^{-c'\tau R}.
\end{equation}
These averaged bounds have constants independent of the period.
An individual-site bound follows on multiplying by the period
cell size. In particular every site belongs to only finitely many
filled supports almost surely.

\paragraph{Geometry and tail measurability}
There are now outermost contours, all with finite filled supports.
Distinct outermost filled supports have mutual supremum distance
at least two. Indeed, for a diagonal step from a hole to the
exterior of its filled support both intermediate orthogonal sites
belong to the support. Thus a diagonal contact, like an edge
contact, would force the two supports to touch or overlap.

The common exterior is unbounded, since otherwise a connected
region outside a large box would be covered by mutually separated
finite sets. It is supremum-connected. Start with a nearest-neighbor
path between two exterior sites. Reroute each excursion through a
filled support along the supremum-connected exterior boundary
from Section~\ref{sec:contour-def}. This detour encounters no
other filled support. The exterior therefore consists of
separated sites of one color $P$. Every infinite
supremum-connected component of separated sites must meet the
exterior and has color $P$.

Consequently $\{P=p\}$ agrees almost surely with the existence of
an infinite supremum-connected component of separated sites of
color $p$. Changing finitely many vertices in a bounded-degree
graph preserves the existence of an infinite component.
For every fixed packing the latter event is thus a tail event
of the independent uniforms. It is therefore independent of every
finite set of uniforms, hence of itself, and has conditional
probability zero or one. This probability is unchanged by finite modifications of
the packing, which alter only finitely many tests at fixed uniforms.
It can be computed after erasing the anchors in any finite set.
Hence $P$ has a physical tail version, invariant under whole-block
translations. Conditioning on $\{P=p\}$ of positive probability
preserves the physical DLR equations \cite[Chapter~7]{Geo}, periodicity on
the block lattice and the independent uniform law.

\subsection{Identification and exact periods}

\paragraph{Exploration from the exterior}
First suppose $P=p$ almost surely for a maximizing color $p$.
Starting with $B_L^c$, explore in the supremum graph through
sites of $B_L$ that are not separated of color $p$. Let $A$ be
the starting set together with all sites reached, let
$U=A^{+1}\setminus A$, and put $\Omega=B_L\setminus(A\cup U)$.
Every site in $U$ is separated of color $p$. With probability
tending to one,
\begin{equation}\label{eq:explore}
                  B_{L-\lceil\sqrt L\rceil}\subset\Omega .
\end{equation}
Indeed all sites inside $B_L$ traversed by any one penetrating
path lie in a single outermost filled support. A violation of
\eqref{eq:explore} requires one of diameter at least $\sqrt L-3$ meeting $B_L$,
whose probability tends to zero by \eqref{eq:surround} and a union bound.

For a fixed possible $A$ the exploration event tests only the
reached sites and separation of color $p$ on $U$. Fix the
exterior of the $p$-adjusted domain of $\Omega\cup U$, including
the crossing tiles and the outside uniforms. Apply
Lemma~\ref{lem:cut} with $W=\Omega$, integrating the uniforms in
$U$ subject to their prescribed outcomes. The tests at the
reached sites use only the fixed data and the prescribed
preliminary labels on $U$. The weights inside have precisely the
$p$ caps and preliminary requirements of the torus prescription.
Moreover $A\cup U$ is nearest-neighbor connected to infinity,
since every diagonal step through $A$ can be replaced by two
orthogonal steps in $A\cup U$. Every support in $\Omega$ thus
has its filled support there. This gives the law $\Xi_p(\Omega)$
and the corresponding physical fillings in the interior.

On \eqref{eq:explore} these laws converge locally to $\mu_p$ uniformly in the
exploration result by the exchange bound of
Section~\ref{sec:block-assembly}. Averaging proves $\nu=\mu_p$
on physical configurations.

\paragraph{Action of physical translations}
For a physical translation $g$ by $v$ let
$gH_r=H_{r+v_2}$ and $gV_r=V_{r+v_1}$, with residues modulo $n$.
The interchange of axes exchanges $H_r$ and $V_r$. For any
periodic Gibbs measure, couple the original packing with its
image under $g$ and use independent uniforms for the two
augmentations on the same grid. Denote the image exterior color
by $P'$. We claim
\begin{equation}\label{eq:color}
                    P'=gP \quad\text{almost surely}.
\end{equation}
It suffices to treat positive unit translations and the interchange
of axes. Inversion and composition then follow by applying the
identity to the corresponding image laws.

Under interchange of axes the preliminary labels transform
exactly at transposed blocks. Under a positive unit translation
compare a block with the block of the same index in the image.
The mark of a tile stays put or advances by $n$ along the
translation axis. At most $m$ assigned tiles are lost, one per
mark in the last row or column. Suppose the initial label is $p$.
By diversity, more than $2m$ tiles are common to the two lists
after matching tiles to their translates. For any longitudinal
residue in the image more than $2m$ of these common tiles have a
different residue, by applying diversity to the corresponding
original residue. An image label in the opposite orientation
would therefore exceed its allowance of $m$ misaligned tiles.
For a label in the same orientation at least one common tile
is aligned in both lists, since each list allows at most $m$
exceptions. This forces the image label to be $gp$. Thus every
nonstar image label in this comparison is $gp$.

If $P=p$ and $P'=p'\ne gp$ had positive joint probability, condition
on that event. Both colors have physical tail versions, and pulling
the image tail back by $g$ preserves tail measurability. The two
conditional marginals are therefore periodic Gibbs measures with
their independent uniforms. They have a common finite-index block
period group after identifying corresponding blocks. Apply \eqref{eq:surround} at
$R=1$ to both and average over this common period cell. Since
$2Ce^{-c'\tau}<1$, with positive probability a corresponding pair
is outside all filled supports in both copies. The labels there
must be $p,p'$, contradicting the comparison. This proves \eqref{eq:color}.

\paragraph{Proof of Theorem~\ref{thm:main}}
Choose a maximizing color $p_0$. Under $\mu_{p_0}$ the physical
tail is trivial, so $P$ is constant almost surely. By \eqref{eq:outer} and
local convergence the preliminary label at the origin equals
$p_0$ with probability $1-O(e^{-c\tau})$. By \eqref{eq:surround} and whole-block
invariance it equals $P$ with probability $1-O(e^{-c'\tau})$.
Thus $P=p_0$.

For each color $p$ take a symmetry $g$ as above with $gp_0=p$.
By \eqref{eq:color} the image $g\mu_{p_0}$ has exterior color $p$. Conversely
any periodic Gibbs measure of exterior color $p$ is taken by
$g^{-1}$ to a measure of exterior color $p_0$, hence to $\mu_{p_0}$
by the exploration argument. This gives a unique such measure
$\mu_p=g\mu_{p_0}$ for each $p$. These $2n$ measures are distinct
by their physical tail events. They inherit extremality, exponential
decorrelation and the coverage estimate from $\mu_{p_0}$.
Conditioning any periodic Gibbs measure on $P$ now gives its
decomposition $\sum_p\nu(P=p)\mu_p$.

By \eqref{eq:color} and uniqueness a translation fixes $\mu_p$ exactly when it
fixes $p$. Thus the translation subgroups are $\mathbb Z\times
n\mathbb Z$ for $H_r$ and $n\mathbb Z\times\mathbb Z$ for $V_r$.
In a horizontal phase, conditional on coverage at a site and
the lower row of the covering tile, its $n$ possible anchor
abscissae are equiprobable by horizontal invariance. In particular
the anchor probability is at least $(1-\delta_q)/n$ on a favored
row and at most $\delta_q/n$ on any other row. The transposed
assertion holds in a vertical phase.\qed

\section{Pressure and density of offset tiles}
\label{sec:corrections}

Write $\mathcal P(z)$ for the limiting log partition function per
physical site. The aligned strip system has pressure
\[
  \mathcal P_{\rm strip}(z)=\frac{\log z}{n^2}+\frac{\log u}{n}
\]
by the normalization of the strip transfer.

\begin{corollary}[Pressure and one-site laws]\label{cor:pressure}
Let $K_n=(n/(n-1))^{n-1}$. In a horizontal state $\mu_{H_r}$
call a tile offset if its lower row is different from $r$
modulo $n$. Use the rotated definition in a vertical state.
As $z\to\infty$,
\begin{align}
 \mathcal P(z)-\mathcal P_{\rm strip}(z)
 &= \frac{K_n-1}{n^2 z}
              +O_n\big(z^{-1-1/n}(1+\log z)^C\big),\label{eq:p-result}\\
 \Pr(x\text{ is covered by an offset tile})
 &= \frac{K_n}{z}
              +O_n\big(z^{-1-1/n}(1+\log z)^C\big).\label{eq:off-result}
\end{align}
The estimate is uniform in the physical site $x$. For a given
one of the $n-1$ offset residues the leading coefficient is
$K_n/(n-1)$ with the same error. For vacancies we obtain
\begin{equation}\label{eq:holes}
 \Pr(x\text{ is vacant})=\frac{\pi_0 q}{u}
                 +\frac{K_n-1}{z}
                 +O_n\big(z^{-1-1/n}(1+\log z)^C\big).
\end{equation}
Here $\pi_0 q/u=q/n+O(q^2)$ is the exact vacancy probability
in an independent strip.
\end{corollary}

For $n=2$ the pressure correction is $1/(4z)$ and the offset
coverage is $2/z$ to leading order. These coefficients agree with
Ramola and Dhar \cite[eqs.~(40)--(43)]{RD}, where offset coverage
is half the difference between total coverage and the row order
parameter. At general $n$ the pressure and mean coverage per
offset residue agree to this order with Nath, Kundu and Rajesh
\cite[eqs.~(62)--(63), (65)--(67)]{NKR} at equal side lengths.
Their $\rho_e$ averages over the $n-1$ offset residues.
We obtain the coefficient for each residue separately.

\subsection{The pressure comparison}

Fix a maximizing color $p$. By \eqref{eq:gas-pressure}, \eqref{eq:stable} and $f_p=f$, its
activities satisfy
\begin{equation}\label{eq:ratio-bound}
  K'_p(\Gamma)\le \rho(\Gamma)e^{C\epsilon |T|}.
\end{equation}
Choose $N_0$ with $a(N_0+1)/2>n+2$. By the exponential shape
bound and $K'_p(\Gamma)\le q^{a|T|/2}$, the sum below over
$|T|>N_0$ is $O(q^{n+2})$. For the remaining sizes use
\eqref{eq:ratio-bound} and \eqref{eq:one-contour}. Thus
\begin{equation}\label{eq:filled-small}
  \sum_{\Gamma:\,x\in\mathcal V(\Gamma)}
           K'_p(\Gamma)=O(q^{n-1}\mathcal L^C)
\end{equation}
for contours with exterior $p$. Exponentiating the sum of
activities bounds the gas partition function, so
$0\le f_p\le Cq^{n-1}\mathcal L^C$.

Assume $p=H_r$, transposing the construction for vertical $p$.
Let $D$ be a rectangle of $k$ by $l$ adjusted blocks, $k,l\ge5$,
and $Z(D)$ the free sum for tiles wholly in $D$. Prescribe exterior
preliminary labels $p$ and require the one-block inner boundary
layer to be separated of color $p$. Include the probabilities of
these outcomes in the sum $Z_p^0(D)$. All outer words are zero.
For the remaining $(k-2)(l-2)$ blocks $\Omega$ we have
\begin{equation}\label{eq:sealed-sum}
 Z_p^0(D)=z^{|D|/n^2}(u e^{\rho_*})^{|D|/n}
     (1-\xi)^{kl} V(\mathbf 0)^{2l}\Xi_p(\Omega).
\end{equation}
Indeed the separated boundary supplies the usual caps towards
$\Omega$ and one $V(\mathbf 0)$ at each outer normal end.
A fictitious separated exterior with zero words is feasible
since $G(\mathbf 0,\mathbf 0)>0$. Only randomizations inside $D$
are used, so $Z_p^0(D)\le Z(D)$.

Conversely, fill two boundary layers with any fixed preliminary
$p$ fillings having all words zero, leaving an arbitrary free
packing in the core. This ensures correctness of the outer layer,
whose separation probabilities are at least $1-3\xi$. Deleting
the anchor positions excluded by this core restriction costs
at most $(1+z)^{O_q(k+l)}$ in the free sum, and the inserted
tiles have weight at least one. Hence the two log sums differ by
$O_q(k+l)$. For squares, \eqref{eq:gas-pressure} and \eqref{eq:sealed-sum} now give
the pressure limit at fixed $q$. Inclusion between consecutive
multiples of $S$ gives the same limit for arbitrary sides, and
a bounded enlargement accounts for the free anchor convention.
In particular
\begin{equation}\label{eq:pressure-id}
 \mathcal P=\mathcal P_{\rm strip}+\rho_*/n
       +S^{-2}\big(\log(1-\xi)+f_p\big)
   =\mathcal P_{\rm strip}+\rho_*/n+O(q^{n+1}\mathcal L^C).
\end{equation}
Substitute $y=1/n+O(q)$ in \eqref{eq:stack-pressure} to obtain
\eqref{eq:p-result}.

\subsection{Offset counts on small supports}

Decorate each contour of the $p$ gas independently with its
support filling, including incident fragments, sampled from
its normalized bare activity. Omit zero activities. Write
$\Pr_\Gamma$ and $\mathbb E_\Gamma$ for this law and expectation.
We couple this gas to the physical prescription up to the first
color change in each branch of the nesting. The two laws agree
on external contours since all $p$ cutoffs are inactive.
Separated faces make a support filling independent of the
fillings of its holes. In each hole with $p_F=p$ the same
agreement holds on $I_F$, so continue there and stop at each
hole with $p_F\ne p$. This couples the decorations of all
explored supports. Every explored block outside the supports is separated of color $p$.

For $|T|\le N_0$, let $Y_T$ count offset tiles assigned to $T$.
With $A_0$ sufficiently large, uniformly in these contours,
\begin{equation}\label{eq:small-support-tail}
 \rho(\Gamma)\Pr_\Gamma\big(Y_T>\mathcal L^5
    \ \text{or some }p_F\ne p\big)=O_{N_0}(q^{n+2}).
\end{equation}
To prove this, insert the collar as in Section~\ref{sec:peierls}.
A selected failed block costs $C^{N_0}e^{-\kappa h/2}$.
Otherwise the regular color on the connected support agrees
with the exterior and with every hole. There are no sleeves or
boundary rectangles. In every successful subdivision all offset
tiles assigned to $T$ lie inside the $O(N_0\mathcal L^2)$ grouped
rectangles, since none crosses a cut.

For one marked excursion longer than $J$ the sum of norms in
its rectangle is at most $Ch e^{-cJ}$ by
Lemma~\ref{lem:excursion-norm}, including the gauge and the
bounded tilt. The disjoint intervals left there cost a constant by
the product bound in Section~\ref{sec:stack-pressure}. Apply
Lemma~\ref{lem:stack-operator} in the other rectangles. A union
bound costs $O_{N_0}(q^{n+2})$ on taking $cA_0>n+3$.

For the remaining excursions multiply by $e^{1/J}$ per offset
tile. A simple stack gains at most $e$. In a short nonsimple
interval each nonempty profile column meets at most $J$ crossing
tiles, so replacing the column bound $t_j$ in
Section~\ref{sec:stack-pressure} by $e t_j$ suffices. The same
product bound gives a constant per rectangle. Removing the factors
on $Y_T>\mathcal L^5$ leaves at most
$\exp(C_{N_0}\mathcal L^2-\mathcal L^5/J)$.
The event on the assigned tiles is imposed before averaging
over subdivisions, and the two excursion bounds apply at each
successful subdivision. This proves \eqref{eq:small-support-tail}.

\subsection{Counting offsets in the physical state}

In the finite prescription let $Y_i$ count offsets assigned to
a central block $i$, and let $A_i$ be the event that $i$ is in
an external filled support. We claim
\begin{equation}\label{eq:offset-filled}
      m^{-2}\mathbb E[Y_i\mathbf1_{A_i}]
           =O(q^{n+1}\mathcal L^C).
\end{equation}
The probability of an explored contour with $i\in\mathcal V$
that either has $|T|>N_0$ or satisfies the event in
\eqref{eq:small-support-tail} is $O(q^{n+2})$ in total.
Indeed the occurrence probability of each gas contour is at most
$K'_p(\Gamma)$, so use \eqref{eq:ratio-bound} and the tail in
\eqref{eq:filled-small}. Here $Y_i\le m^2$. Otherwise $i$ cannot
lie in a stopped hole. On an explored support $Y_i\le\mathcal L^5$,
giving a contribution at most
$m^{-2}\mathcal L^5\Pr(A_i)$. In a separated block of color $p$
the conditional mean of $Y_i$ given its words and the contour
data is $O(Sm q^n\mathcal L^C)$, by summing
\eqref{eq:stackratio} and conditioning on diversity. This gives
$O(q^n\mathcal L^C)\Pr(A_i)$ after division by $m^2$.
Since $\Pr(A_i)=O(q^{n-1}\mathcal L^C)$ and $n\ge2$, the claim
follows.

By the same uniform conditional mean we may also discard the event
that $i$ is outside external filled supports but either horizontal
neighbor lies inside one. On the retained event the two words
are independent with common law $V(a)V(\bar a)$. On any $j\le J$
coordinates the density relative to $\pi^{\otimes j}$ is uniformly
$1+O(q^{n-1}\mathcal L^C)$. Indeed by the bounded differences
estimate of Section~\ref{sec:background} the log density varies by
$O(jq^{n-1}\mathcal L^C)$ when changing these coordinates at fixed
remaining coordinates. Normalize conditionally, then average.

At fixed words before the diversity test a specified stack has
probability equal to its weight \eqref{eq:stackratio} times the
probability that its groups are free in the stack gas. The latter
is $1+O(q^{n-1}\mathcal L^C)$ by the sum of incident weights.
Conditioning on diversity costs $O(q^{n+2})$ in the expectation of
$Y_i/m^2$. Under the two product word laws the mean weight is
$q^n u^{-nj}\pi_0^j$ up to relative error $O(q^{n+2})$,
by \eqref{eq:strip-mix} in the denominator and the stationary
vector in each numerator. Passing to the actual words and
including the probability of the retained event each give a
relative error $O(q^{n-1}\mathcal L^C)$.
For fixed $j\le J$ each depth sequence has
$(S-7n+1)(m-j-5)$ allowed starts with the $3n$
margin. After division by $m^2$ this is $n+O_n((j+1)/m)$.
Summing the $j-1$ offset tiles in each stack and charging
the excluded margins and lengths as
in Section~\ref{sec:background}, we obtain
\[
 \frac{\mathbb E Y_i}{m^2}
   = n q^n\sum_{j\ge2} (j-1)b_j y^j
                  +O(q^{n+1}\mathcal L^C)
   = n q^n\frac{(n-1)y^2}{(1-y)^n}
                  +O(q^{n+1}\mathcal L^C).
\]
In the infinite-volume limit the left side is the offset
coverage probability at a mark. It is the same at every
physical site because each transverse residue occurs exactly
once among the $n$ possible lower ordinates and horizontal
translation symmetry is exact. Setting $y=1/n+O(q)$ gives
\eqref{eq:off-result}. For a particular offset $d\in\{1,\ldots,n-1\}$ count
penetrations equal to $d$ instead. The depth sequences correspond
bijectively to the weak compositions of $j-1$ into $n-1$ counts,
all with equal weights. Permuting these counts divides the leading
term by $n-1$. The other phases follow by symmetry.

\subsection{Where the additional vacancies occur}

We compute \eqref{eq:holes} directly. Differentiating an
asymptotic estimate for the pressure would require separate control
of its error. Work in the horizontal state. Mark a column of a
row group as blocked if an offset tile intersects it. This column
consists of $n$ physical sites. No aligned tile can occur in it.
Write $H_i$ for the number of vacant sites in the blocked columns
of the adjusted block of $i$. We first show
\begin{equation}\label{eq:blockedholes}
 \frac{\mathbb E H_i}{S^2}=(K_n-1)q^n+O(q^{n+1}\mathcal L^C).
\end{equation}

Use the same finite-volume prescription and then pass to its
limit. In a block outside the external filled supports all
blocked columns come from its own stacks, and every stack
accounts for exactly $n^2$ vacant sites in these columns.
For a block inside the external filled supports, charge a blocked
column to any offset tile meeting it. The assigned block of the
tile is within one step and must itself be in a filled support,
since stacks of exterior separated blocks stay inside their own
adjusted squares. Each offset tile is charged for at most $2n$
columns of groups, or $2n^2$ physical sites. Thus
\eqref{eq:offset-filled} applied to the neighboring blocks gives
an error $O(q^{n+1}\mathcal L^C)$ after division by $S^2$.
For the exterior separated block the preceding stack calculation
applies with one in place of $j-1$. This gives
\[
 n q^n\sum_{j\ge2} b_j y^j+O(q^{n+1}\mathcal L^C)
 =(K_n-1)q^n+O(q^{n+1}\mathcal L^C)
\]
as claimed.

We also need the frequency of short gaps. In one row group
call a maximal run of unblocked columns a gap. The probability
that a given column ends a blocked run and is followed by a
gap of length less than $S/8$ and then another blocked column
is $O(q^{n+1}\mathcal L^C)$. Indeed average the indicator over
all groups in a central block and the middle half of its
abscissae, with the entire gap and both endpoints then in the
same block. In an exterior separated block this is impossible,
since a single group there meets at most one stack. In a filled
support the expected fraction of blocked columns is already
$O(q^{n+1}\mathcal L^C)$ by the same charge to nearby $Y_i$.
The resulting bound on the average gives the pointwise bound
in the limit, by invariance under horizontal translations and
translations by whole groups. Without the second endpoint or
the gap restriction, the probability of a blocked column is
$O(q^n)$ by \eqref{eq:off-result}.

On a sealed unblocked run of length $l$ the vacancy count in
columns has mean
\begin{equation}\label{eq:gap}
 l\frac{\pi_0 q}{u}
       +q\,\partial_q\log (\mathsf M^l)_{00}.
\end{equation}
This follows by applying $q\,\partial_q$ to the logarithm of the
renewal sum $u^l(\mathsf M^l)_{00}$ and using $u'=\pi_0$.
The last term is bounded by a constant for all $l$ and by
$O(q)$ for $l\ge S/8$. For $ql\ge1$ the denominator is bounded
below by the fixed-time minorization giving
\eqref{eq:short-contraction} in Section~\ref{sec:background}
and stochasticity. Put $R=\mathsf M-vv^T$. For $l\ge1$,
$\mathsf M^l=vv^T+R^l$ and $\|R^l\|\le C e^{-b_n ql}$
by \eqref{eq:strip-mix}. The derivatives of $R$ and $v$ are
bounded, so the product rule gives
\[
 |\partial_q(\mathsf M^l)_{00}|\le C+C l e^{-b_n q(l-1)} .
\]
This gives the two bounds in this range since
$e^{-b_n qS/8}=O(q^{10n+100})$ by the choice of $B_1$.
For $ql<1$, the weights for $d$ vacancies are
$q^d\binom{(l-d)/n+d}{d}$ for $d\equiv l\bmod n$, $0\le d\le l$.
Successive weights at $d+n$ and $d$ have ratio at most
$(ql)^n/[(d+1)\cdots(d+n)]\le1/2$. The mean is therefore bounded.

For the use of \eqref{eq:gap} take a long finite interval in a
fixed group. Condition on all anchors except those placing an
aligned tile wholly inside the interval and group. Remove the
blocked columns and any occupied fragments of aligned tiles
entering at either end. The DLR conditional is a product of
sealed renewal laws on the remaining intervals, since precisely
the placements wholly inside each of them are possible.
At most two end intervals require the uniform $O(1)$ error in
\eqref{eq:gap} irrespective of their lengths. In the other gaps
the $O(q)$ error for long gaps is multiplied by frequency
$O(q^n)$, and the bounded error for short gaps by frequency
$O(q^{n+1}\mathcal L^C)$. Divide by length, take expectations
and let the length tend to infinity. The omission of blocked
columns from the main term costs $O(q^{n+1})$ since
$\pi_0 q/u=O(q)$. Each vacant unblocked column accounts for
$n$ vacant sites. Thus the vacancy fraction averaged over the $n$
rows is $\pi_0 q/u$ plus \eqref{eq:blockedholes} up to the stated
error. Total coverage is constant at every site by the same
translation argument as for offset coverage. This proves
\eqref{eq:holes}.\qed

\section{Sliding and the longitudinal correlation scale}
\label{sec:sliding}

We state the results for $\mu_{H_r}$, with the transposed
statements for the vertical states.

\begin{corollary}[Longitudinal phase changes]\label{cor:sliding}
Choose $b$ distinct row groups of the preferred residue. In each
choose a finite nonempty interval $I_i$ of columns. The joint
law of the tiles and vacancies seen there, including the anchors
of tiles hitting the indicated sites, has total variation distance
at most
\begin{equation}\label{eq:strip-tv}
 C_n\sum_{i=1}^b (q^{n-1}+q^n |I_i|)
\end{equation}
from the corresponding law in independent stationary strips.

In particular, on rescaling the longitudinal coordinate by $q$,
the locations of the wholly vacant columns of any fixed number of
groups converge on bounded intervals to independent Poisson
processes of intensity $1/n$. In the limit the longitudinal phase
of each strip starts uniformly at the left endpoint and advances by
one modulo $n$ at each point in its group.

For $d\ge1$ and $qd$ bounded, the anchor correlation on a favored
row satisfies
\begin{equation}\label{eq:mode}
 \operatorname{Cov}_{\mu_{H_r}}(\sigma_{(0,r)},\sigma_{(d,r)})
    =\frac1{n^2}\sum_{\substack{\omega^n=1\\\omega\ne1}}
       \omega^d \exp\big((\omega^{-1}-1) qd/n\big)+O_n(q),
\end{equation}
where the error constant may depend on the bound on $qd$.
For local observables of norm at most one, with
fixed finite support shapes at distance $d$ in supremum norm,
there are $C,c>0$ independent of $q$ such that
\begin{equation}\label{eq:all-dist}
              |\operatorname{Cov}_{\mu_{H_r}}(A,B)|
                      \le C e^{-c qd}.
\end{equation}
\end{corollary}

Along a sequence $d\equiv0\bmod n$ with $qd$ converging to
a sufficiently small positive constant, the covariance in
\eqref{eq:mode} therefore stays bounded away from zero.

\paragraph{From offset density to independent strips}
Let $P$ be the stochastic transfer of Section~\ref{sec:background}.
In its stationary chain a step $0\to0$ gives a vacancy,
$0\to n-1$ starts a tile and all other steps are forced.
A bridge with inward penetrations $s,\bar t$ is the chain with
endpoint states $s,t$, since the conjugating factors cancel at
fixed endpoints. For the path on an interval $I$ with first and
last states $a,b$ and buffers $l_1,l_2$, the density relative to
stationarity is
\[
  \frac{(P^{l_1})_{s a}(P^{l_2})_{b t}}
       {\pi_a(P^{l_1+|I|+l_2})_{s t}},
\]
so the total variation distance is at most
$Ce^{-cq\min(l_1,l_2)}$ by \eqref{eq:strip-mix} when
$q\min(l_1,l_2)$ is large, and trivially otherwise. The path
determines all tiles hitting $I$.

In every chosen group first expose the offset tiles. A fixed
column is blocked with probability at most $Cq^n$ by
\eqref{eq:off-result}. The chance that any chosen interval is
hit is at most $Cq^n\sum_i|I_i|$. Otherwise extend each
interval on both sides by the same number $l_i$ of columns,
as far as possible without a blocked column and up to a
deterministic limit $L$. For $0\le l<L$, the event $l_i=l$
with the interval unblocked requires a blocked column at one of
two specified positions. Its unconditional probability is at most
$Cq^n$.

Condition on the other anchors, leaving free just the aligned
tiles contained in the extended intervals and their respective
groups. As in the gap calculation, the inside laws are independent
bridges with any entering fragments prescribed by the exterior.
Formally one partitions according to the finitely many possible
extension lengths. On each part the test defining them involves
only offset anchors and is measurable outside the set of free
anchors, so the DLR equations apply. The joint distance from the
product law is bounded by the sum of the bridge errors. Averaging
costs at most
\[
        C b\left(e^{-c q L}
                    +q^n\sum_{l=0}^{L-1} e^{-cql}\right)
\]
in addition to the probability of a hit. Sending $L$ to infinity
gives \eqref{eq:strip-tv}. This use of the density requires no
independence of the offset tiles.

\paragraph{The phase changes and their modes}
In a stationary strip the successive visits to state zero give
independent choices between a one-column wait with probability
$q/u$ and a tile with probability $u^{-n}$. The distance to
the first vacancy to the right of a cut is the initial state
plus $n$ times the number of failed trials before the first wait,
with distances counted from the next column. Subsequently
interarrival lengths are one plus $n$ times independent such
geometric counts. Multiplication by $q$ gives independent
exponential limits of mean $n$, also independent of the initial
state, which has asymptotically uniform law. The expected number
of waits in a fixed rescaled interval is bounded, so truncating
to a fixed number of arrivals and then increasing the truncation
justifies point-process convergence there. At a cut the residue
is the cut coordinate plus the remaining occupation length modulo
$n$. It advances by one exactly at a wait. This proves the
process assertions by \eqref{eq:strip-tv}.

The stationary anchor probability is $y=\pi_0u^{-n}$.
For $d\ge1$ the probability of two strip anchors at distance $d$
is $y u^{-n}(P^{d-1})_{n-1,0}$. The characteristic polynomial is
$x^n-(q/u)x^{n-1}-u^{-n}$. Its roots at $q=0$ are the simple
$n$th roots of unity. Differentiating there with $u'(0)=1/n$ gives
\[
 n\omega^{n-1}\lambda'_\omega(0)=\omega^{n-1}-1,\qquad
 \lambda_\omega(q)=\omega+(1-\omega)q/n+O(q^2).
\]
The spectral projectors vary by $O(q)$ by polynomial interpolation
at the simple roots. At $q=0$ the chain decrements modulo $n$,
so $(P^{d-1})_{n-1,0}=\mathbf1_{n\mid d}=n^{-1}\sum_{\omega^n=1}\omega^d$.
Thus the coefficient of $\lambda_\omega^{d-1}$ in this entry
is $\omega/n+O(q)$. The stationary term contributes exactly
$y^2$ to the two-anchor probability. Expanding the other powers
for bounded $qd$ gives \eqref{eq:mode}, since
\eqref{eq:strip-tv} costs $O(q^{n-1})$ on the intervening
interval. At $n=2$ the result is $(-1)^d e^{-qd}/4+O(q)$.

\paragraph{A uniform exponential estimate}
For $d\ge Dq^{-1}\mathcal L$ and $D$ sufficiently large,
enclose the first support with a two-block buffer in a box of
bounded block size. The covariance estimate following \eqref{eq:exchange} in
Section~\ref{sec:block-assembly} applies at a block distance
$R\ge c d/S$. Since $\tau=a\log(1/q)$ and
$S=h\lceil B_1\mathcal L\rceil$, we have $\tau R\ge c' qd$,
giving \eqref{eq:all-dist} in this range. The same estimate
holds in all symmetry images of the maximizing state.

For smaller $d$ enclose both observables in intervals on the
bounded number of groups meeting their supports, using one
interval per group, of length at most $d+O(1)$. The total
variation error is $O(q^{n-1}\mathcal L)$ by
\eqref{eq:strip-tv}. In the product law the covariance is
zero if the groups are disjoint. Otherwise for large $d$ the
horizontal separation is at least $d-O(1)$ and applying
\eqref{eq:strip-mix} on the shared groups gives $C e^{-c qd}$.
The total variation error is also at most $C e^{-c' qd}$ on taking
$c'<(n-1)/D$. This proves \eqref{eq:all-dist}.\qed

\section{The cost of losing order in a large square}
\label{sec:surface}

For an $L$ by $L$ square $Q$ of lattice sites let $N_p(Q)$ count
the sites not covered by a tile aligned with phase $p$. This
includes vacancies. Here $L$ is an arbitrary observation length,
unrelated to the meshes in the counting argument.

\begin{corollary}[Surface-order bounds]\label{cor:surface}
Fix $n\ge2$ and $0<\varepsilon<1$. For sufficiently large $z$,
uniformly in $p$, the location of $Q$, and
$L\ge C z^{1/n}\log z$,
\[
 e^{-C L}
 \ \le\ \mu_p\big(N_p(Q)\ge\varepsilon L^2\big)
 \ \le\ e^{-c L}.
\]
The constants and activity threshold may depend on $n,\varepsilon$.
\end{corollary}

\paragraph{Blocks with many offsets}
Set $\alpha=\varepsilon/64$ and take $\delta<\alpha/4$ in the
regularity test before choosing the other parameters.
By Theorem~\ref{thm:main} this gives the same measures for
sufficiently large $z$. Indeed each construction exhausts the
periodic extremal measures, and the translation subgroups and
favored residues identify the labels. Work with a maximizing
exterior $p=H_r$ and use symmetry for the other phases. Since
$S=h\lceil B_1\mathcal L\rceil\asymp z^{1/n}\log z$, it suffices
to treat $L\ge S$.

Let $E_i=\{Y_i>\alpha m^2\}$. A separated block of color $p$
has at most $m$ assigned offsets, so it cannot satisfy $E_i$.
For a contour with exterior $p$ decorated as in
Section~\ref{sec:corrections}, put
\[
 W(\Gamma)=\{i\in T:E_i\}\ \cup\
                    \bigcup_{F:\,p_F\ne p} F .
\]
This set is determined by the decoration and the hole colors.
In particular a hole of another color is counted in full,
independently of its filling.

\paragraph{A projection bound on the $h$-mesh}
Insert the collar as in Section~\ref{sec:peierls} and let
$f_0$ count all failed $h$-centers in the nominal blocks of $T$.
Give each other $h$-cell of $T$ its regular color. Give the
$h$-cells of every complementary region, including those far
outside the collar, its prescribed color.

Any two adjacent colored cells agree. Inside $T$ this follows
by overlap. At a contact with a complementary large block, the
nine-by-nine window of the regular cell also covers its neighboring
$h$-cell in that block. For example a horizontal family supplies
at least $c h$ disjoint stick witnesses across that neighboring
cell, with heights in its middle half. Use an $h/8$ subband there.
Even restricting to tiles strictly inside that cell, for each
possible abscissa residue there are at least $c' h^2$ tiles of
another abscissa residue, all with the vertical residue of the
witnesses. Their marks are in the neighboring large block.
Since $c'h^2>m$, any other preliminary label there is impossible.
This proves the assertion also at such contacts. Complementary
edge neighbors have the same prescribed color by definition.

Every failed cell and every cell of color different from $p$
belongs to the Cartesian product of the two coordinate projections
of the failed cells. Indeed if the horizontal or vertical line
of a differently colored cell met no failed cell, its color
would propagate along that line to infinity. There are therefore
at most $f_0^2$ failed or differently colored cells together.

In a regular $h$-cell of color $p$ at most $\delta h$ columns
have a vacancy anywhere in its nine-by-nine window. In every
other column a crossing stick pins the grouping throughout that
window. At most $\delta h^2$ sites of the cell can consequently
be covered by offset squares. A block of $T$ satisfying $E_i$
has at least $\alpha S^2-O_n(S)$ sites covered by offset tiles,
allowing for the width-$n$ spill of its assigned tiles across
the nominal boundary. Such a block must thus contain at least
$(\alpha/2)(S/h)^2$ failed or differently colored cells.
Every block in a differently colored hole consists entirely of
such cells. We have proved
\begin{equation}\label{eq:projection}
               |W(\Gamma)|\le (2/\alpha)(h/S)^2 f_0^2 .
\end{equation}

\paragraph{Retaining the cost of the failures}
In the selection of failed large blocks in Section~\ref{sec:peierls}
take them greedily in decreasing order of their numbers of
failures. Delete the radius-two neighborhood after each choice.
The selected blocks account for at least $f_0/25$ failures.
In each of them retain a maximal set of failed centers with
disjoint enlarged windows. Each retained center excludes at
most $21^2$ centers including itself. If $k_i$ are the
retained counts, then $f_0\le25\cdot21^2\sum_i k_i$.
Use this inequality before dropping any test conditions.
By \eqref{eq:several} of Lemma~\ref{lem:stepped-ends}, the norm
for the corresponding $3S$ square is at most
$\exp(o(h)-\kappa h k_i)$.
There are at most $2^{(S/h)^2}=e^{o(h)}$ possible lists per
selected block. The other choices still cost $C^N$, where $N=|T|$.

Thus for some $c_3,c_4,a'>0$ the sum with the insertion
$e^{c_3h f_0}\mathbf1_{\{f_0\ge1\}}$ after adding the collar
is at most $e^{-c_4 h}q^{a'N}$. Indeed reserve half the loss
$\kappa h\sum_i k_i$ for the $o(h)$ terms per selected block
and the covering estimate \eqref{eq:cover}. The other half
pays for the insertion and $c_4 h$ since $\sum_i k_i\ge1$
on the indicated event.

Fix a nonempty set $\mathcal D$ of $M$ test blocks. Put
$\lambda=c_5 S/\sqrt M$. With $w=|W(\Gamma)\cap\mathcal D|$,
\eqref{eq:projection} gives, for $0<c_5\le c_3\sqrt{\alpha/2}$,
\[
 e^{\lambda w}-1\le
  \lambda |\mathcal V(\Gamma)\cap\mathcal D|\,
       e^{c_3 h f_0}\mathbf 1_{\{f_0\ge1\}}.
\]
Indeed $w$ is bounded by both $M$ and the right side of
\eqref{eq:projection}, hence by their geometric mean.
The left side depends only on the decorated support and its
colors, so it can be inserted in the bare activity \emph{before}
adding the collar. The right side applies to every realization
of the collar. Using \eqref{eq:ratio-bound} and decreasing the
exponent of $q$ slightly, we get
\begin{equation}\label{eq:exp-decoration}
 K'_p(\Gamma)\,\mathbb E_\Gamma(e^{\lambda w}-1)
 \le \lambda|\mathcal V(\Gamma)\cap\mathcal D|\,
                          e^{-c_4 h}q^{a''N}
\end{equation}
for some $a''>0$.

\paragraph{Summing over all depths}
In the coupling of Section~\ref{sec:corrections} each explored
block satisfying $E_i$ belongs to a decorated support. Every
unexplored block is in a stopped hole and hence belongs to
$W(\Gamma)$ for its parent contour. Thus the number
$N_{\mathcal D}$ of blocks of $\mathcal D$ satisfying $E_i$
in the physical prescription is at most the sum of $w$ over
the decorated gas.

Expand the product of $1+(e^{\lambda w}-1)$ over the gas.
Joint occurrence probabilities are bounded by products of
activities, including for nested contours. Thus
\[
 \mathbb E e^{\lambda N_{\mathcal D}}
 \le \exp\left(\sum_\Gamma
         K'_p(\Gamma)\mathbb E_\Gamma(e^{\lambda w}-1)\right)
 \le \exp(C \lambda M e^{-c_4 h})
\]
by \eqref{eq:exp-decoration} and the exponential shape bound
for filled supports containing a site. Take the physical limit
and apply the exponential Markov inequality to get
\begin{equation}\label{eq:alarm}
       \mu_p(N_{\mathcal D}\ge\alpha M)\le e^{-c S\sqrt M}.
\end{equation}

Use the blocks meeting the enlargement of $Q$ by $n$ sites
on each side. For $L\ge S$ and large $z$,
$L^2/S^2\le M\le16 L^2/S^2$. If at least $\varepsilon L^2/2$
sites are covered by offset tiles, their assigned blocks are
in $\mathcal D$ and
\[
       \sum_{i\in\mathcal D}Y_i\ge
        \varepsilon L^2/(2n^2)\ge 2\alpha M m^2 .
\]
This forces $N_{\mathcal D}\ge\alpha M$ and costs $e^{-c L}$.
For at least $\varepsilon L^2/2$ vacancies use the DLR equations
on the set of all anchors whose tiles meet $Q$. On this event
the anchor count there is at most
$((L+2n)^2-\varepsilon L^2/2)/n^2$. Every exterior allows
$\lfloor L/n\rfloor^2$ tiles wholly in $Q$. The crude count
$2^{(L+2n)^2}$ of candidate subsets therefore gives probability
at most $e^{-c L^2\log z}$. This proves the upper bound.

\paragraph{Constructing a domain of another residue}
Take a square $D$ of $k$ by $k$ adjusted blocks containing $Q$
with margins at least $5S$ and $kS=O(L)$. First seal its boundary.
In the finite prescription require the layers immediately inside
and outside the boundary to lie outside all external filled
supports. In the gas this forbids every contour whose filled
support meets these layers. By \eqref{eq:filled-small} their
summed activities are $O(k)$. Exponentiating this sum bounds
the cost of reinserting them, so the event has probability at
least $e^{-Ck}$.

The two layers are now separated with color $p$. Requiring
zero words at the $2k$ normal contacts across the boundary has
conditional probability $V(\mathbf0)^{4k}\ge e^{-CkS}$.
Indeed the definition of $V$ gives $V(\mathbf0)\ge e^{-CS}$,
since $v_s$ are bounded below, the exponent before centering
is nonnegative and its mean is $O(S^2q^n\mathcal L^C)=o(S)$.
The transverse contacts are already sealed. Passing to the
limit proves that no tile crosses the boundary of $D$ with
probability at least $e^{-CL}$.

Given this sealing event the DLR equations for anchors of tiles
wholly in $D$ give precisely the free gas there. The event is
measurable in the other anchors. Its conditional partition sum
$Z(D)$ is at most $e^{\mathcal P|D|}$ by tiling larger squares
with independent copies of $D$ and taking the pressure limit.

Inside $D$ remove a bottom band of height $S+1$ and a top
band of height $S-1$, leaving a rectangle $D'$ of $k$ by
$k-2$ blocks. Seal the two interfaces.
Translate the block construction and marks up by one site in
$D'$. This favors $p'=H_{r+1}$ with the same maximizing weights
as $p$ in translated coordinates. Use \eqref{eq:sealed-sum}
on $D'$ with the translated boundary condition. By \eqref{eq:gas-pressure},
$\log\Xi_p(\Omega')=f_p k(k-2)+O(k)$ for the interior
$(k-2)(k-4)$ blocks $\Omega'$. Thus \eqref{eq:pressure-id} and
$V(\mathbf0)\ge e^{-CS}$ give a lower sum of at least
$e^{\mathcal P|D'|-CkS}$.

In this prescription, uniformly at every site of $Q$, the
probability of coverage in the new residue is $1-o(1)$ by
\eqref{eq:outer} and the separated-block estimate, which is uniform in the
words. In particular the expected fraction covered in the old
residue is at most $(1-\varepsilon)/2$ for large $z$.
By Markov's inequality at least half the restricted sum in $D'$
satisfies the event of the corollary.

Fill each remaining band by independent vertical
strips of width $n$ with sealed ends. A strip of height
$l=S\pm1$ gives exactly
$z^{l/n}u^l(\mathsf M^l)_{00}$, at least
$c_n z^{l/n} u^l$ by mixing. This is why a change of transverse
residue by one does not require a vacant line across the box.
The two bands together thus give at least
\[
 \exp\big(\mathcal P_{\rm strip}|D\setminus D'|-C k S\big)
          \ge \exp\big(\mathcal P |D\setminus D'|-C' L\big),
\]
since $\mathcal P-\mathcal P_{\rm strip}=O(q^n)$,
$|D\setminus D'|=O(SL)$ and $q^n S=O(1)$.
Combining these lower sums, the upper bound on the free
partition function in $D$ and the sealing probability proves
the lower bound.\qed

\end{document}